\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{graphicx,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric,decorations.pathreplacing}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage{authblk}

\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{graph isomorphism, topological minors, fixed-parameter tractability, permutation groups, labeling cosets, hypergraph isomorphism}
\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Graph Isomorphism with an Excluded Topological Minor},
  pdfauthor={Xuda Ye, Deming Chu, Zhihan Zhang},pdfsubject={Deterministic isomorphism testing and automorphism groups for graphs excluding a clique subdivision},
  pdfkeywords={\PaperKeywords}}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\F}{\mathbb F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\Hom}{\operatorname{Hom}}
\renewcommand{\subsectionmark}[1]{}

\tcbset{gi definition/.style={enhanced,breakable,lines before break=12,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false}}
\tcolorboxenvironment{definition}{gi definition}
\tikzset{
  gi arrow/.style={-{Stealth[length=4.5pt,width=4.5pt]},draw=Accent,line width=.8pt},
  gi edge/.style={draw=Ink,line width=.72pt,line cap=round},
  gi point/.style={circle,minimum size=5.5pt,inner sep=0pt,draw=Ink,fill=white,line width=.75pt},
  gi root/.style={diamond,inner sep=0pt,minimum size=9pt,draw=Ink,fill=Accent},
  gi rule/.style={draw=Rule,line width=.55pt},
  gi label/.style={font=\small,text=Ink}
}
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup
    \centering
    \vspace*{.012\textheight}%
    {\color{Ink}\fontsize{25}{30}\selectfont\bfseries\@title\par}
    \vspace{8pt}
    {\color{Accent}\rule{4em}{.7pt}\par}
    \vspace{9pt}
    {\@author\par}
    \vspace{8pt}{\@date\par}
    \vfill
    \begin{minipage}{.90\textwidth}
      {\centering\large\bfseries\color{Ink}Abstract\par}
      \medskip
      We give a deterministic algorithm for testing isomorphism of two graphs on at most $n$ vertices each. For every integer $h\Ge3$ such that neither graph contains a subdivision of $K_h$, the algorithm uses $h^{O(\log h)}n^{O(1)}$ bit operations. Given only the two graphs, it returns generators of both automorphism groups and an isomorphism if one exists. The \hyperref[note:verification]{Lean~4 formalization} verifies this theorem, the time bound for automatic parameter selection and a separate bound for hypergraphs with repeated edges.
\space

      \medskip
      {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
    \end{minipage}\par
    \vfill
    \begin{minipage}{.90\textwidth}
      \hypertarget{contents}{}\pdfbookmark[0]{Contents}{tocentry}
      {\noindent\large\bfseries\color{Ink}Contents\par}
      \smallskip\hrule\vspace{5pt}
      \@starttoc{toc}
    \end{minipage}\par
    \vspace*{10pt}
  \endgroup
  \clearpage}
\renewcommand{\l@section}[2]{%
  \par\addvspace{3.2pt}\noindent
  \begingroup\color{Ink}\@tempdima=1.8em #1\nobreak\hfill #2\par\endgroup}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.65ex \@plus -.85ex \@minus -.2ex}{1.15ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother
\title{Graph Isomorphism with an\\Excluded Topological Minor}
\author[1]{Xuda Ye}
\author[2]{Deming Chu}
\author[3]{Zhihan Zhang}
\affil[1]{Department of Mathematics, Purdue University}
\affil[2]{Department of Computer Science, Purdue University}
\affil[3]{Department of Computer Science and Operations Research, Université de Montréal}
\date{\today}

\begin{document}
\linespread{1.065}\selectfont
\thispagestyle{empty}
\maketitle
\pagestyle{fancy}

\section{Isomorphism across a common boundary}\label{sec:intro}

Remove the two vertices marked by diamonds in either graph of Figure~\ref{fig:ends}. Four paths of length two remain. Put the diamonds back and look at just one of the four paths, keeping its edges to the diamonds. We can match it to any one of the paths in the other drawing. In some matches we must exchange the two diamonds. How many of these choices can we make at once?

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm]
  \foreach \dx/\rr/\ss in {0/3/1,7.05/2/2}{
    \begin{scope}[shift={(\dx,0)}]
      \coordinate (x) at (0,0);
      \coordinate (y) at (5.5,0);
      \draw[gi edge] (x) -- (y);
      \foreach \i/\yy in {1/1.25,2/.48,3/-.48,4/-1.25}{
        \coordinate (a) at (1.75,\yy);
        \coordinate (b) at (3.75,\yy);
        \draw[gi edge] (x)--(a)--(b)--(y);
        \pgfmathsetmacro{\vdir}{\yy>0?.34:-.34}
        \ifnum\i>\rr
          \coordinate (c) at ($(b)+(-.32,\vdir)$);
          \draw[gi edge] (b)--(c);
        \else
          \coordinate (c) at ($(a)+(.32,\vdir)$);
          \draw[gi edge] (a)--(c);
        \fi
        \node[gi point] at (a) {};
        \node[gi point] at (b) {};
        \node[gi point,fill=Accent!22] at (c) {};
      }
      \node[gi root,label=left:$x$] at (x) {};
      \node[gi root,label=right:$y$] at (y) {};
      \node[gi label] at (2.75,-1.97) {$B_{\rr,\ss}$};
    \end{scope}
  }
\end{tikzpicture}
\space
  \caption{Four paths between $x$ and $y$ in addition to the edge $xy$. The shaded circles are the leaves.}
  \label{fig:ends}
\end{figure}

Start with the edge $xy$ and add $r+s$ internally disjoint paths $xa_i b_i y$. Attach a leaf to $a_i$ on $r$ of them and to $b_i$ on the other $s$. Write $B_{r,s}$ for the resulting graph. For $r+s\Ge3$ the vertices $x,y$ have degree at least four and all other vertices have degree at most three. Hence an isomorphism must take the pair $\{x,y\}$ to the corresponding pair. Its choice on this pair either preserves the two counts or interchanges them. Each choice that gives the right counts extends, by pairing paths having the leaf at the same end. Thus $B_{3,1}$ is isomorphic to $B_{1,3}$, but the two graphs in the figure are nonisomorphic, even though they have the same degree sequence.

The degree at $x$ can be arbitrarily large. The choice we have to make in common concerns just two vertices. In a graph of maximum degree $d$ we can bound the number of neighbors of a single vertex by $d$. We shall work with a restriction which allows many neighbors, and which often gives a small set of vertices where the choices have to agree.

\begin{definition}\label{def:exclusion}
A \emph{subdivision} of a graph $F$ consists of distinct \emph{branch vertices}, one for each vertex of $F$, and a path between the corresponding branches for each edge of $F$. The interiors of these paths are pairwise disjoint and avoid all branch vertices. A graph contains $F$ as a \emph{topological minor} if some subgraph is such a subdivision. The subgraph need not be induced.
\end{definition}

A subdivision of $K_h$ needs $h$ vertices of degree at least $h-1$. Thus maximum degree $d$ excludes a subdivision of $K_{d+2}$. All the graphs $B_{r,s}$ exclude a subdivision of $K_4$. Indeed, a leaf cannot occur in such a subdivision. Once the leaves have been removed, only $x$ and $y$ can have degree at least three. The number of paths between the two vertices is immaterial.

\subsection{The main theorem}\label{sec:main}

We consider finite simple undirected graphs. A graph of order $v$ has vertex set $[v]=\{0,\ldots,v-1\}$, with $[0]=\varnothing$. Each neighbor list may be given in any order. An isomorphism from $G$ to $H$ is a bijection $\sigma:V(G)\to V(H)$ such that $\{u,v\}\in E(G)$ if and only if $\{\sigma(u),\sigma(v)\}\in E(H)$. Write $\Iso(G,H)$ for the set of all such maps and $\Aut(G)$ for the group $\Iso(G,G)$. We allow disconnected graphs and graphs of different orders. Logarithms have base two. We count bit operations, including the costs of reading the input and writing the permutations. For an algorithm let $T(n,h)$ be its worst cost over pairs of graphs on at most $n$ vertices each, both excluding a subdivision of $K_h$.

\begin{maintheorem}\label{thm:main}
There is a single deterministic algorithm with the following property. Given two graphs $G,H$ on at most $n$ vertices each, it gives generators of $\Aut(G)$ and $\Aut(H)$ on every input. It also reports nonisomorphism or gives an isomorphism $\sigma$ from $G$ to $H$. For every integer $h\Ge3$ such that neither graph contains a subdivision of $K_h$, its number of bit operations satisfies
\begin{equation}\label{eq:main}
            T(n,h)\Le C\,2^{a\lceil\log(h+2)\rceil^2}(n+2)^c,
\end{equation}
with absolute positive constants $C,a,c$. Equivalently, for $n\Ge2$ the bound is $h^{O(\log h)}n^{O(1)}$. The input consists solely of the two graphs.
\end{maintheorem}

We write $v^\sigma=\sigma(v)$ and compose maps from left to right, so $v^{fg}=(v^f)^g$. For isomorphisms $\sigma$ and $\tau$, $\tau\sigma^{-1}$ is an automorphism of $G$ and $\sigma^{-1}\tau$ is an automorphism of $H$. Conversely, composing $\sigma$ with any such automorphism gives an isomorphism. The output thus specifies
\begin{equation}\label{eq:iso}
              \Iso(G,H)=\Aut(G)\sigma=\sigma\Aut(H),\qquad \Aut(H)=\sigma^{-1}\Aut(G)\sigma.
\end{equation}
The two generating sets are returned even when this set is empty. The empty graph has the trivial group on zero points. The same algorithm permits fixed colors on vertices and on the two orientations of each edge, with the exclusion imposed on the underlying graph. Colors are strings compared by equality. They can be replaced by common integer names in time polynomial in their total length. For \eqref{eq:main} we allow a fixed polynomial in $n+2$ for this length.

\begin{table}[!htb]
  \centering
  \begingroup
\small
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.36}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Parameter} & \textbf{Prior bounds} & \textbf{Source} & \textbf{Theorem~\ref{thm:main}}\\
\midrule
\multirow{2}{*}{Maximum degree $d$}
 & $n^{O(\log d)}$ & \citet{HJ26} & \multirow{2}{*}{$d^{O(\log d)}n^{O(1)}$}\\
 & $d^{O(\log d)}n^{O(1)}$ & \citet{YCL} & \\
\midrule
\multirow{2}{*}{Treewidth $w$}
 & $2^{w\polylog(w)}n^{O(1)}$ & \citet{GNSW18} & \multirow{2}{*}{$w^{O(\log w)}n^{O(1)}$}\\
 & $n^{\polylog(w)}$ & \citet{Wiebking20} & \\
\midrule
\multirow{2}{*}{Euler genus $g$}
 & $2^{O(g^4\log g)}n^{O(1)}$ & \citet{Neuen24genus} & \multirow{2}{*}{$g^{O(\log g)}n^{O(1)}$}\\
 & $n^{\polylog(g)}$ & \citet{Neuen} & \\
\midrule
\multirow{2}{*}{Excluded $K_{3,s}$ minor}
 & $2^{O(s^4\log s)}n^{O(1)}$ & \citet{Neuen24genus} & \multirow{2}{*}{$s^{O(\log s)}n^{O(1)}$}\\
 & $n^{\polylog(s)}$ & \citet{Neuen} & \\
\midrule
\multirow{2}{*}{Planar deletion number $k$}
 & $n^{\polylog(k)}$ & \citet{GNW23} & \multirow{2}{*}{$k^{O(\log k)}n^{O(1)}$}\\
 & $f(K_{k+5})n^{O(1)}$ & \citet{LPPS22} & \\
\midrule
\multirow{2}{*}{Excluded $K_h$ minor}
 & $n^{\polylog(h)}$ & \citet{GNW23} & \multirow{2}{*}{$h^{O(\log h)}n^{O(1)}$}\\
 & $f(K_h)n^{O(1)}$ & \citet{LPPS22} & \\
\midrule
Excluded $K_h$ subdivision & $n^{\polylog(h)}$ & \citet{Neuen24topo} & $h^{O(\log h)}n^{O(1)}$\\
\bottomrule
\end{tabular*}
\endgroup
\space
  \caption{Deterministic isomorphism bounds on at most $n$ vertices. We round small arguments up to two. The last column counts bit operations. The implicit factor $f(F)$ in \citet{LPPS22} depends only on the excluded minor $F$. Their theorem does not guarantee that $f$ is computable.}
  \label{tab:comparison}
\end{table}

\subsection{Dependence on the graph parameter}\label{sec:comparison}

A minor is obtained by deleting vertices or edges and contracting edges, discarding loops and repeated edges. Contracting along the subdivided edges shows that each topological minor is a minor. The converse fails even for cliques. To form a clique minor we can contract a whole tree in place of each branch vertex. A tree can have many leaves even when its maximum degree is three.

There are consequently two ways to arrive at the last row of Table~\ref{tab:comparison}. A degree bound limits the number of paths leaving a branch. A bound on treewidth or genus can exclude a clique even as a minor. The two ways of reasoning lead to the same choice of algorithm. In the table $\polylog(s)$ denotes a polynomial in $\log s$, which may differ from row to row. Where earlier algorithms place the parameter in different parts of the running time we give both estimates. We compare the decision problem common to the algorithms.

For fixed maximum degree the polynomial-time algorithm of \citet{Luks82} keeps groups of possible maps as it proceeds through a graph. The exponent of the graph order in the bound of \citet{GNS23} is polynomial in the logarithm of the degree. The preprint of \citet[Theorem~1.1]{HJ26} gives an exponent linear in that logarithm. The first row recovers the bound of \citet[Theorem~1]{YCL} using their algorithm for explicit actions.

For exclusion of a fixed topological minor, \citet{GM15} gave a polynomial-time test. The dependence of the exponent on the forbidden order was reduced to a polynomial in its logarithm by \citet[Theorem~1.1]{Neuen24topo}. What changes if $h$ grows with $n$? For $h$ of order $\log n$, the parameter factor in \eqref{eq:main} is $2^{O((\log\log n)^2)}$. This is eventually smaller than every fixed positive power of $n$.

At the other extreme every graph on at most $n$ vertices excludes a subdivision of $K_{n+1}$. For $n\Ge2$, taking $h=n+1$ in \eqref{eq:main} recovers the general bound $n^{O(\log n)}$ of \citet[Corollary~1.2]{HJ26}. This fallback applies to every row.

Treewidth illustrates the difference between the two older estimates. For a fixed width the bound of \citet[Theorem~1]{GNSW18} has a common polynomial exponent. For a width growing like a power of $n$ the bound of \citet[Theorem~43]{Wiebking20} is still quasipolynomial. The latter theorem is stated for connected graphs. One can compare all pairs of components and check that their isomorphism types have the same multiplicities. This costs only a polynomial factor, and taking a component cannot increase the width.

The two estimates for Euler genus in Table~\ref{tab:comparison} use the exclusion of $K_{3,4g+3}$ as a minor on a surface of Euler genus $g$. See \citet[Theorem~1.3 and Corollary~1.4]{Neuen} and \citet[Theorem~1.1 and Corollary~7.5]{Neuen24genus}. For graphs on a surface, \citet{Kawarabayashi15} reports a linear running time for fixed Euler genus. The genus row records bounds with explicit parameter dependence.

For excluded minors, \citet[Theorem~1.1]{GNW23} give the exponent in the penultimate row. The other bound in that row concerns a stronger output. The algorithm of \citet[Theorem~1.1]{LPPS22} computes a canonical labeling, chosen separately for each graph so that isomorphic graphs give identical labeled graphs. The excluded minor $F$ is part of the input, and the polynomial exponent is independent of $F$. With an upper bound $k$ on the planar deletion number one can supply $K_{k+5}$ to that algorithm. Theorem~\ref{thm:main} gives an explicit computable bound for decision and for the output in \eqref{eq:iso}.

\subsection{Comparing the attachments}\label{sec:idea}

Suppose a set of vertices has already been identified in each graph and we wish to match these sets. Each remaining component is attached to a subset of the identified vertices. Call that subset its boundary. We require an isomorphism of the component together with its boundary to preserve the boundary as a set. It can still permute the boundary points. Choose a reference copy of the component with its boundary and number the boundary vertices. The isomorphisms from that copy to another give a whole set of possible labelings of the second boundary. For a single component these labelings form a coset. For many components on the same boundary we obtain an unordered list of cosets, with repetitions.

In Figure~\ref{fig:ends} either end of a path can be recognized once the two diamonds have been specified as a set. Each coset therefore consists of just one map, and the list records how often each of two maps occurs. On a boundary of $b$ vertices, even one coset can have $b!$ elements. Trying all permutations of the components would introduce another factorial, with no bound on its argument in terms of $b$. We shall keep only those parts of a partition of the possible labelings which actually occur in the list. The partition will become finer while the number of its occupied parts stays bounded by the length of the list.

There is a second difficulty even when each list can be compared quickly. Imagine two lists on boundaries with one vertex in common. Each list may admit many maps, but the possible images of the common vertex in the two comparisons may be disjoint. We need to know all the possibilities on each boundary, and we need to impose them on a single map of the part already identified. Even a decision algorithm benefits from having the whole family of maps available.

We use the structural results of \citet{GNW23} and \citet{Neuen24topo} to choose where to cut the graph. They bound the size of each boundary and allow us to construct groups of candidate maps by color refinement. The component together with its boundary can be as large as the graph we started with. What decreases is the number of vertices still in the interior. This lets us make a single cut at each stage. During refinement, even the family of sets to be compared can change as the classes split. For actions on a given list of points we use the transport algorithm of \citet{YCL}. A family of subsets presents a further difficulty. A candidate permutation can send a listed subset to one missing from the list. In Appendix~\ref{sec:subset-proof} we compare incidence counts on successively longer tuples, using the counts already matched to compress the next comparison. This proves the subset transport result of Section~\ref{sec:transport} without enumerating the translates.

The size of a boundary and the number of times it occurs enter very differently. For example, if a component can be changed into any other by a map fixing the boundary pointwise, then any permutation of these components is possible. There can be as many such components as there are vertices off the boundary. The large symmetric group they give is easy to describe once we know which components can be exchanged. Introducing it at the start of the comparison would make the cost depend on its degree. We construct the exchanges only after comparing the labelings.

The graph applications in Section~\ref{sec:families} follow from Theorem~\ref{thm:main}. For hypergraphs we use subset transport directly. Sections~\ref{sec:cores} and~\ref{sec:extension} reduce the graph problem to the comparison of one list at a time. The first estimate in Section~\ref{sec:labelings} already gives a fixed-parameter algorithm, as we show in Section~\ref{sec:shorter}. For the sharper estimate we refine the partition of the labelings by passing to successively smaller groups. Sections~\ref{sec:linear} and~\ref{sec:simple} construct the two kinds of refinements. Section~\ref{sec:exclusion} returns to the graphs and accounts for the whole computation.
\space
\clearpage
\section{Polynomial ranges and hypergraph isomorphism}\label{sec:families}

For graphs take $n$ to be the larger of the two orders. Suppose for a moment that $n=2^{j^2}$ and both graphs exclude a subdivision of $K_{2^j}$, for an integer $j\Ge2$. Although $2^j$ grows faster than any fixed power of $j$, the square of its logarithm is just $j^2$. The factor for the excluded order in Theorem~\ref{thm:main} is therefore at most a fixed power of the order bound. The same calculation gives a range of parameters for each of the families in Table~\ref{tab:comparison}.

\begin{corollary}\label{cor:range}
The algorithm of Theorem~\ref{thm:main} runs in polynomial time on every family of pairs with a common excluded order satisfying
\begin{equation}\label{eq:range}
                     h\Le 2^{O(\sqrt{\log(n+2)})}.
\end{equation}
The exponent of the polynomial can depend on the constant in this bound. The algorithm needs neither the constant nor the excluded order.
\end{corollary}
\begin{proof}
For $h\Ge3$ the hypothesis gives $\lceil\log(h+2)\rceil^2=O(\log(n+2))$. The factor preceding $(n+2)^c$ in \eqref{eq:main} is then polynomial in $n+2$.
\end{proof}

Every fixed power of $\log n$ lies in this range. A subpolynomial bound by itself does not suffice for the calculation. For instance, the square of the logarithm of $2^{(\log n)^{2/3}}$ is $(\log n)^{4/3}$. We use \eqref{eq:range} as a sufficient condition throughout.

\begin{table}[htbp]
  \centering
  \begingroup
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xcc@{}}
\toprule
\textbf{Condition on each graph} & \textbf{Excluded order} $h$ & \textbf{At most} $2^{O(\sqrt{\log n})}$\\
\midrule
Maximum degree at most $d$ & $d+2$ & $d$\\
At most $k$ vertices of degree greater than $d$ & $\max\{k+1,d+2\}$ & $k,d$\\
\midrule
Treewidth at most $w$ & $w+2$ & $w$\\
Pathwidth or tree-depth at most $p$ & $p+2$ & $p$\\
Vertex cover of size at most $k$ & $k+2$ & $k$\\
Feedback vertex set of size at most $k$ & $k+3$ & $k$\\
\midrule
Euler genus at most $g$ & $5+\lceil\sqrt{6g}\rceil$ & $\sqrt{g}$\\
Deletion of at most $k$ vertices gives a planar graph & $k+5$ & $k$\\
Deletion of at most $k$ vertices leaves maximum degree at most $d$ & $k+d+2$ & $k,d$\\
\midrule
Exclusion of $K_{3,s}$ as a minor & $s+3$ & $s$\\
Exclusion of an $a$-vertex graph as a minor or topological minor & $a$ & $a$\\
Every block excludes a subdivision of $K_u$, with $u\Ge3$ & $u$ & $u$\\
A set of at most $k$ vertices meets every subdivision of $K_u$ & $k+u$ & $k,u$\\
\midrule
Uncolored graphs whose complements satisfy an earlier row & \multicolumn{2}{c@{}}{Use that row on both complements}\\
\bottomrule
\end{tabularx}
\endgroup
\space
  \caption{Sufficient conditions for polynomial time, for $n\Ge2$. The middle column gives the order of an excluded clique subdivision, increased to three if necessary. The right column lists the quantities subject to the bound in its heading.}
  \label{tab:polynomial}
\end{table}

Each row of Table~\ref{tab:polynomial} can be used on its own. Take common upper bounds on the indicated parameters of the two graphs. In particular we need no algorithm for finding an embedding, an optimal decomposition or a smallest deletion set. In the first thirteen rows the parameters bound the time on the given graphs. The last row applies the algorithm to their complements.

\subsection{Branches, minors and bags}\label{sec:branches}

A subdivision of $K_h$ with $h\Ge d+2$ has at least $h$ vertices of degree greater than $d$. If at most $k$ vertices have such degree, it suffices to take $h$ greater than $k$ as well. There is no restriction on the degrees of these exceptional vertices. For example, one vertex can be joined to every other vertex without violating the condition with $k=1$ if the remaining degrees are at most $d$.

Let $F$ be any simple graph on $a$ vertices. From a subdivision of $K_a$, keep the branches and just the paths for the edges of $F$. This gives a subdivision of $F$, including one branch for each isolated vertex of $F$. It also gives $F$ as a minor. In particular, excluding $K_{3,s}$ as a minor allows the choice $h=s+3$. The two graphs being compared may even exclude different graphs of the same order, since the resulting excluded clique is the same.

\begin{definition}\label{def:tree}
A \emph{tree decomposition} assigns a set of vertices, called a \emph{bag}, to each node of a tree. Each vertex occurs on a nonempty connected subtree, and the ends of each edge occur together in some bag. The \emph{treewidth} is the minimum, over all such decompositions, of the largest bag size minus one. For \emph{pathwidth} the tree must be a path.
\end{definition}

Deleting vertices or edges cannot increase treewidth. On contracting an edge, replace the two ends wherever they occur by the new vertex. The subtrees for the ends meet in a bag containing the edge. Hence their union is connected and no bag has grown. It follows that a minor has treewidth at most that of the original graph.

The bags containing any one vertex of a clique form a subtree meeting every other such subtree. These subtrees have a common node. Indeed, root the decomposition tree and in each subtree take the node closest to the root. A deepest one of the chosen nodes belongs to every subtree, since it lies between the closest node of that subtree and a point of intersection with the subtree for which it was chosen. Thus $K_h$ has treewidth $h-1$. Width at most $w$ therefore excludes a $K_{w+2}$ minor.

This argument applies to pathwidth immediately. For tree-depth at most $p$ there is a rooted forest of height at most $p$, counted in vertices, in which the ends of every edge are comparable by ancestry. Take as the bag at a vertex the chain from its root to itself. The bags containing that vertex occupy precisely its descendant subtree, including the vertex. Joining roots of different trees via an empty bag gives a tree decomposition. For a vertex cover take a central bag consisting of the cover and attach a copy enlarged by one vertex for each vertex outside it. A cover of size $k$ gives width at most $k$.

\subsection{Surfaces and deletion sets}\label{sec:deletion}

An embedding on a closed connected surface puts distinct vertices at distinct points and draws edges without crossings, with their interiors disjoint from the vertices. The Euler genus of the surface is two minus its Euler characteristic. The Euler genus of a graph is the minimum Euler genus of such a surface on which it embeds.

Suppose a subdivision of $K_h$ is embedded on a surface of Euler genus $g$. Following each path as a single edge gives an embedding of the clique. Thicken this embedded graph and cap the resulting boundary circles by disks. This gives a cellular embedding on a surface of Euler genus at most $g$, since replacing the complementary surfaces by disks cannot lower the Euler characteristic. For $h\Ge3$ each face has length at least three. The sum of the face lengths is twice the number of edges. Euler's formula now gives
\begin{equation}\label{eq:euler}
                   \binom h2\Le3h-6+3g,\qquad (h-3)(h-4)\Le6g.
\end{equation}
For $h=5+\lceil\sqrt{6g}\rceil$ both factors on the left of the second inequality exceed $\sqrt{6g}$. Thus the same choice gives $h=5$ on the sphere.

A vertex removed from the interior of a subdivided edge can interrupt a path between two surviving branches. The following observation accounts for these interruptions as well as for the branches that are removed.

\begin{lemma}\label{lem:delete}
If deleting at most $k$ vertices leaves a graph excluding a subdivision of $K_u$, then the original graph excludes a subdivision of $K_{u+k}$. The same implication holds for clique minors.
\end{lemma}
\begin{proof}
In a subdivision with $u+k$ branches, discard every branch in the deletion set. For a deleted interior vertex discard one end of its path if both ends are still present. Each deletion costs at most one branch, because the path interiors are disjoint. Every path joining two of the remaining branches survives. Any $u$ of them would give the forbidden subdivision.

For a clique minor take disjoint connected sets of vertices, one per clique vertex, with an edge between every two sets. Discard the sets meeting the deletion set. At least $u$ sets remain, with all required edges between them.
\end{proof}

A feedback vertex set leaves a forest, which has no subdivision of $K_3$. A planar deletion set leaves a graph excluding $K_5$ even as a minor, since edge contractions preserve planarity and \eqref{eq:euler} rules out a planar $K_5$. These give $k+3$ and $k+5$ in Lemma~\ref{lem:delete}. The minor assertion explains the two earlier bounds for planar deletion in Table~\ref{tab:comparison}. In particular the question of \citet[Question~5.17]{Neuen26} asks for a simple strongly uniform fixed-parameter test for this parameter. The substitution $h=k+5$ gives strong uniformity with an explicit parameter function. The group calculations used to obtain it are substantial.

If the graph left after deletion has maximum degree $d$, the same lemma gives $k+d+2$. This condition concerns degrees measured \emph{after} deletion. For example, all the surviving vertices may initially be adjacent to all $k$ deleted ones. In each application, taking a sum of two quantities satisfying \eqref{eq:range}, or adding an absolute constant, leaves the order in the same range.

\subsection{Blocks and complements}\label{sec:blocks}

A block is a maximal 2-connected subgraph, a bridge with its ends, or an isolated vertex. Here 2-connectivity requires at least three vertices and connectivity after any one vertex is deleted. A subdivision of $K_u$ for $u\Ge3$ is 2-connected. Removing a branch leaves the subdivided clique on the other branches with possible paths attached. Removing an interior point leaves the ends of that path joined through a third branch. In either case the graph stays connected. The whole subdivision must therefore lie in a single block. We can use the same excluded order on all blocks even when the reasons for exclusion differ. Planar blocks and blocks of bounded degree can be joined at a cut vertex in arbitrary numbers.

For uncolored graphs the complement has exactly the same automorphisms, and complementing both inputs preserves the set of isomorphisms itself. This gives the last row of Table~\ref{tab:polynomial}, including dense graphs such as those in which each vertex has few nonneighbors. If it is unknown which side of the complementation satisfies a useful bound, alternate the bit computations on the two pairs and keep the first completed answer. Both computations are correct on all inputs. Constructing the complements and interleaving the computations cost at most a polynomial overhead.

\subsection{Large minors and small boundaries}\label{sec:large-minors}

How much can be gained by allowing contractions in a minor to behave differently from paths in a subdivision? Fix $q\Ge5$. Replace each vertex of $K_q$ by a tree of maximum degree three with $q-1$ leaves. Assign one leaf to each incident edge and join the assigned leaves of different trees according to the edges of $K_q$. The resulting graph has maximum degree three and minimum degree two. Contracting each tree gives a $K_q$ minor.

Now replace each edge of this graph by $q$ paths of length two, using a fresh interior vertex for each path. The old vertices all have degree at least $2q$. Keeping one path for each edge and contracting one edge of each retained path shows that the $K_q$ minor is still present. Yet we can take $h=5$ for every $q$. In a subdivision of $K_5$ all branches would have to be old vertices. The four paths out of a branch must reach four distinct old vertices on first leaving it through the new vertices. Two paths reaching the same old vertex would share an interior point, pass through another branch or end at the same branch. There are only three possible old neighbors. This proves the exclusion and gives graphs with arbitrarily many vertices of large degree and arbitrarily large clique minors. For each replaced edge the two old ends are a common boundary for $q$ new components when those ends are removed.

Sparsity alone gives a different situation. Take an arbitrary simple graph, subdivide every edge once and attach three private leaves to every original vertex. The result is bipartite. In any nonempty subgraph some vertex has degree at most two, since the original vertices form an independent set and all other vertices have degree at most two. Thus the graph is 2-degenerate. With $v$ original vertices and $e$ edges it has $4v+e$ vertices and $3v+2e$ edges. For $v>0$ the edge count is less than twice the vertex count.

The vertices of degree at least three are precisely the original vertices. The two neighbors of each degree-two vertex recover an edge. Every isomorphism of the original graphs extends by mapping the new edge vertices and matching the private leaves, and every isomorphism of the resulting graphs restricts to an original one. A polynomial test under these sparsity conditions alone would therefore give a polynomial test on arbitrary graphs. We next use a different feature of a bipartite graph, the size of one of its parts.

\subsection{Hypergraphs by incidence}\label{sec:hypergraphs}

Use the same vertex set $[v]$ for a hypergraph of order $v$. Each edge is a subset of the vertices, possibly empty or repeated. Write it as a binary incidence row. An isomorphism is a vertex bijection whose permutation of the columns matches the multisets of rows.

\begin{corollary}\label{cor:hypergraphs}
Given two hypergraphs with at most $n$ vertices and at most $m$ explicitly listed edge occurrences each, a deterministic algorithm returns generators of both vertex automorphism groups and either an isomorphism or a negative answer. Its bit complexity is
\begin{equation}\label{eq:hypergraphs}
                    (n+2)^{O(\log(n+2))}(m+1)^{O(1)}.
\end{equation}
\end{corollary}

For $n\Ge2$ and $m\Ge1$ the bound reads $n^{O(\log n)}m^{O(1)}$. One can see the different roles of $n$ and $m$ in the incidence graph. Color the original vertices red and add a blue vertex for each edge occurrence, adjacent to its members. The red vertices form a cover of size at most $n$ in a graph of order at most $n+m$. Deleting them leaves an independent set, so Lemma~\ref{lem:delete} gives the excluded order $\max(3,n+2)$. Each hypergraph isomorphism extends by pairing occurrences of each edge with those of its image. Restriction to the red vertices forgets just the permutations of equal occurrences.

We give a direct proof in Section~\ref{sec:objects}. Recording a multiplicity on the row itself lets us work on the vertices alone, without decomposing the incidence graph.
\space
\section{Transport on the original points}\label{sec:transport}

An automorphism of a graph permutes its connected components. Its effect on the component names gives very little information when the graph is connected. Even in the disconnected case we must recover all the maps inside a component after its image is known. Much of the proof uses actions of this kind. We keep the group on its original points and specify separately how it acts on the objects being compared.

\subsection{Families of maps}\label{sec:maps}

Write $S_v=\Sym(\{1,\ldots,v\})$. On graph vertices we use the equivalent action on $[v]$ by identifying vertex $i$ with letter $i+1$. Permutation groups are given by generators, each written as the list of images of the points. For two copies of a set we may specify a bijection $z$ from the source to the target. For a permutation group $\Pi$ on the source, the candidate maps form the right coset $\Pi z=\{gz:g\in\Pi\}$. When the points have auxiliary data, the actions of the generators and the effect of $z$ on the auxiliary domains will be given or computed.

\begin{definition}\label{def:answer}
The \emph{transporter} of $x$ to $y$ in $\Pi z$ consists of the maps $f\in \Pi z$ with $x^f=y$. A \emph{complete answer} reports the empty set or gives one such $f$ and generators of the source stabilizer $\Pi_x$ on the original points. The set of solutions is then $\Pi_x f$.
\end{definition}

Indeed, any two solutions differ on the source by an element fixing $x$, as in \eqref{eq:iso}. For a second condition we can work in the group just obtained. If $f$ is the representative, to impose $u^{kf}=v$ on $k\in \Pi_x$ we transport $u$ to $v^{f^{-1}}$ in $\Pi_x$. If this gives $Jw$, the answer on the two conditions is $Jwf$. We shall use this order when we index the boundaries of both graphs by sets on the first.

An acting group may itself be given as a quotient $\Gamma=L/K$, with $K\trianglelefteq L\Le S_v$. The \emph{permutation cover} is $L$ with its quotient map $\pi$ to $\Gamma$. For an answer $Ju$ in $\Gamma$ we require a lift of $u$ and generators of $\pi^{-1}(J)$. In particular the denominator $K$ survives. An auxiliary action of $\Gamma$ may have a further kernel. All of this kernel survives an ordinary transport condition in that action.

\begin{lemma}\label{lem:merge}
Suppose a nonempty union of explicitly given cosets $K_i z_i$ between two fixed sets is known to be a single coset. For any one representative $z$ from the list the union is
\begin{equation}\label{eq:merge}
                   \langle K_i,\ z_i z^{-1}\ \text{for all } i\rangle z.
\end{equation}
\end{lemma}
\begin{proof}
Multiplying the union on the right by $z^{-1}$ gives a group. It contains $z_i z^{-1}$ and every $kz_i z^{-1}$ with $k\in K_i$. Dividing the latter by the former on the right puts $k$ in the group. Conversely every element of the group has the indicated product form.
\end{proof}

We shall apply the lemma to restrictions of genuine isomorphisms. A collection of guesses for their restrictions need have no such closure property.

\subsection{The group parameter and the input size}\label{sec:groups}

\begin{definition}\label{def:composition}
For $t\Ge5$ write $\Gamma\in\widehat\Gamma_t$ if every composition factor of $\Gamma$ embeds in $S_t$. This includes factors of prime order. For $\Gamma=L/K$ we check the factors of $\Gamma$, allowing arbitrary composition factors in $K$.
\end{definition}

A composition series is a subnormal series with simple factors, and a section is a quotient of a subgroup. At each comparison we pass to a stabilizer and use the following property.

\begin{lemma}\label{lem:sections}
The class $\widehat\Gamma_t$ is closed under taking sections, extensions and finite direct products. It contains $S_b$ for $b\Le t$.
\end{lemma}
\begin{proof}
Let a nontrivial simple group $T$ be a section of $S_t$. Choose a subgroup $J\Le S_t$ of smallest order admitting an epimorphism $\phi$ onto $T$. If $i$ is a point moved by $J$, minimality gives $\phi(J_i)<T$ for the stabilizer $J_i$. The index of $\phi(J_i)$ in $T$ is at most $[J:J_i]\Le t$. Acting on its cosets embeds $T$ in $S_t$, since the kernel is a proper normal subgroup of $T$.

Intersect a composition series of $\Gamma$ with a subgroup. Each resulting factor embeds in a factor of the original series. On refinement to a composition series, each simple factor is therefore a section of $S_t$. The first paragraph applies. A composition series of a normal subgroup followed by the inverse image of a composition series of the quotient proves the assertions about quotients and extensions. Direct products are successive extensions, and the first paragraph applies also to $S_b\Le S_t$.
\end{proof}

Count generators, images, objects and multiplicities in the input length $B$. Let $v$ be the cover degree including fixed points and $a$ the largest auxiliary degree, domain size or dimension. Charge the characteristic $p$ by value, taking $p=1$ outside field calculations. For $s\Ge0$ put
\begin{equation}\label{eq:size}
             N=\max\{16,B,v,a,t,p\},\quad r_s=\lceil\log(s+2)\rceil,\quad
             \mathfrak q_s=2^{r_s^2}.
\end{equation}
We use $\mathfrak q_t$ for the group parameter and $\mathfrak q_b$ for a boundary of size $b$. Extension fields are specified by a basis and arithmetic over the prime field. The bounds count deterministic bit operations as in \citet[Lemma~2.8]{YCL}. All polynomial exponents are absolute.

\subsection{Permutation calculations}\label{sec:permutation}

By \citet[Lemmas~3.3 and~3.4]{YCL}, orbits, transport of one point, pointwise stabilizers, orders, constructive membership, images and kernels of specified homomorphisms of permutation quotients can be computed in $N^{O(1)}$ bit operations. In constructive membership the expression for an element is a straight-line program of products and inverses of generators. Evaluating it on the images gives the element's action on a second domain. In a quotient action the denominator acts trivially.

For clarity, suppose a homomorphism $\rho$ is specified by generator images. Pair each generator with its image on the disjoint union of the two sets of permutation points. For quotient presentations take lifts and add the two denominators separately. The resulting group represents the graph of $\rho$. This lets us lift an element of the image, and by adjoining the kernel to lifts of generators we obtain the full inverse image of any subgroup given inside the image. We use this operation repeatedly. We can also shorten a generating list on $v$ points, retaining a generator only when it increases the generated group. Each increase at least doubles the order. The bound $\log(v!)$ on the number of increases allows us to store at most $(v+1)^2$ generators after every calculation.

We also use \citet[Proposition~4.17]{YCL} for a chief series, Sylow subgroups and the minimal normal subgroups of a section with trivial solvable radical, all in polynomial time in the explicit size. A chief series of $\Gamma$ consists of subgroups normal in $\Gamma$, with no further $\Gamma$-normal term insertable between consecutive terms. The corresponding factors are minimal normal in their respective quotients. We recall the needed computations on the individual factors when they arise.

\subsection{Conditions on a common group element}\label{sec:tables}

Let $\Gamma$ act on a finite set $\Lambda$. Matching strings requires $c_i=c'_{i^g}$ for all $i\in\Lambda$. We may also need to constrain the map inside each object, even for elements inducing the same permutation of $\Lambda$.

\begin{definition}\label{def:table}
A \emph{compatible table} in $\Gamma$ has entries $T_{ij}$, each empty or a coset in $\Gamma$, with
\begin{equation}\label{eq:rectangle}
     g\in T_{ij}\ \Longrightarrow\ i^g=j,\qquad
     T_{ij}T_{i'j}^{-1}T_{i'j'}\subseteq T_{ij'}.
\end{equation}
A solution is a $g\in \Gamma$ with $g\in T_{i,i^g}$ for all $i\in\Lambda$. If $\Lambda=\varnothing$, every element of $\Gamma$ is a solution.
\end{definition}

If $g,h,k$ solve the table, fix $i$ and put $j=i^g$, $i'=j^{h^{-1}}$ and $j'=(i')^k$. Reading the three entries in \eqref{eq:rectangle} shows that $gh^{-1}k$ satisfies the condition at $i$. Hence a nonempty solution set is a coset. For strings we keep all maps sending $i$ to $j$ if the colors agree and none otherwise. Equality of colors gives the second condition in \eqref{eq:rectangle}. Other tables may distinguish elements in the kernel of the action on $\Lambda$.

\begin{proposition}\label{prop:explicit}
Let $\Gamma=L/K$ lie in $\widehat\Gamma_t$. Intersecting two subgroup cosets in $\Gamma$, solving a compatible table in $\Gamma$ and transporting strings of fixed colors in an explicit action of $\Gamma$ each have bit complexity
\begin{equation}\label{eq:explicit}
                (\mathfrak q_t N)^{O(1)}=2^{O(\log^2(t+2))}N^{O(1)}.
\end{equation}
For a nonempty answer $Ju$ the algorithm returns a lift of $u$ and at most $(v+1)^2$ generators of $\pi^{-1}(J)$ on $L$. For strings $J$ is the full source stabilizer.
\end{proposition}
\begin{proof}
Apply \citet[Corollary~24.12]{YCL} with $d=t$ in their Definition~4.16. Counting all generator images and table entries gives $\max\{16,t,v,|\Lambda|,B\}\Le N$ by \eqref{eq:size}, with $\Lambda=\varnothing$ for intersection. For the linear parts of the internal affine tests, \citet[Lemmas~10.3 and~12.2]{YCL} supply permutation sources for nonempty sets of moving rows and for pairs acting on an elementary abelian chief factor, respectively. Short domains use \citet[Proposition~7.2]{HJ26}.
\end{proof}

When a map of a large set is required to agree with one of several maps on a smaller set, we can let the two maps act side by side. The diagonal records their agreement even when the smaller set is allowed to move.

\begin{lemma}\label{lem:small-restriction}
Let $\Pi\Le\Sym(D)$ belong to $\widehat\Gamma_t$ and let $U,V\subseteq D$ have the same size, at most $b$. Given a coset $K\sigma$ of bijections $U\to V$, one can find all $g\in\Pi$ with $g|_U\in K\sigma$ in $(\mathfrak q_t\mathfrak q_b N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Use a separate copy of $U$ in the second coordinate of $D\times U$. In the product action of $\Pi\times K$ carry the diagonal to the graph of $\sigma$,
\begin{equation*}
                   \{(x,x):x\in U\}\quad\longrightarrow\quad
                   \{(x^\sigma,x):x\in U\}.
\end{equation*}
A pair $(g,k)$ succeeds precisely when $x^g=(x^k)^\sigma$ for every $x\in U$. In particular $U^g=V$. By Lemma~\ref{lem:sections} the product belongs to $\widehat\Gamma_{\max(t,b)}$. Compare the two indicator strings by Proposition~\ref{prop:explicit}, presenting the group on the disjoint union of the two domains. Project the complete answer to $\Pi$. This retains all freedom off $U$ and gives the entire group when $U$ is empty.
\end{proof}

\subsection{Sets of objects that occur in the input}\label{sec:objects}

A family of subsets of a domain can be much shorter than the list of its translates. For example, a graph may have only one component on a particular boundary. Before matching the families we cannot assume that the group permutes the boundaries which occur. The following is the precise result on subsets used in this paper.

\begin{proposition}\label{prop:subsets}
Let $J\Le\Sym(I)$ belong to $\widehat\Gamma_t$. Given two explicitly listed sets $\cA,\cB$ of subsets of $I$, the complete transporter of $\cA$ to $\cB$ in $J$ can be computed in $(\mathfrak q_t N)^{O(1)}$ bit operations, independently of any bound on the sizes of the subsets.
\end{proposition}

We give the proof in Appendix~\ref{sec:subset-proof}. The first comparison is a string on ordered pairs of points, including one extra fixed point. After a successful comparison the stabilizer acts on a space of dimension at most the number of listed subsets. This suffices for the next comparison.

Suppose now that a group $\Pi\Le S_v$ in $\widehat\Gamma_t$ acts on $I$, possibly with a kernel. To compare multisets of binary rows on $I$, use the set of one-positions of each row. Give each row its fixed tag, if any, and combine equal tagged rows by adding their binary multiplicities. Discard zero totals. Append two separate blocks of fixed positions for injective binary codes of the tag and the total. The same codes are used on the two sides. This produces distinct subsets. Adjoin a disjoint copy of $[v]$ on which every generator acts as originally given, unused by any subset. The combined action gives a group isomorphic to $\Pi$ by projection onto this copy. Applying Proposition~\ref{prop:subsets} and restricting the whole answer to the copy retains all the maps on the original points. Shorten the generators on these points as in Section~\ref{sec:permutation}. With a representative between two domains pull back the target first as in Section~\ref{sec:maps}.

\Needspace{12\baselineskip}
\begin{proof}[Proof of Corollary~\ref{cor:hypergraphs}]
On each input with $v$ vertices take $J=S_v$ and $t=\max(5,v)$. By Lemma~\ref{lem:sections} this group belongs to $\widehat\Gamma_t$. For each distinct edge $E$ with multiplicity $c(E)>0$, use the single subset
\begin{equation*}
              E\ \cup\ \{v+i:\text{bit $i$ of $c(E)$ is one}\}.
\end{equation*}
Number the bits from zero, starting with the least significant, and use the same width on both sides. The last positions are fixed, so a permutation matches the coded subsets exactly when it matches the edge multisets. An empty edge gives a nonempty subset of the fixed positions. An empty list gives no subsets.

Compare each input with itself by Proposition~\ref{prop:subsets} and restrict the generators to $[v]$ to obtain both vertex automorphism groups. Reject unequal vertex counts. Otherwise compare the lists and restrict a witness to $[v]$ or report failure. This includes $v=0$. The data have size polynomial in $(n+2)(m+1)$, while $t$ depends only on $v$. Substitution in \eqref{eq:size} gives \eqref{eq:hypergraphs}.
\end{proof}

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:records}
Let $\Pi\Le S_v$ belong to $\widehat\Gamma_t$ and act on a letter set and a marker set. A record $(c,Z)$ consists of a marker $c$ and a finite set $Z$ of ordered tuples of letters. Markers and letters move under their respective actions. Complete transport of multisets of these records in a candidate family $\Pi z$ takes $(\mathfrak q_t N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Discard records of multiplicity zero on each side. First compare the two sets of all tuples occurring in the remaining records. If the letter domain is $\Omega$ and the largest tuple length on either side is $L$, encode a tuple by the subset
\begin{equation*}
                    (x_1,\ldots,x_j)\ \longmapsto\
                    \{(i,x_i):1\Le i\Le j\}\ \subseteq \{1,\ldots,L\}\times\Omega .
\end{equation*}
The positions are fixed, so the code keeps the order, repetitions and length, including length zero. Use the binary row construction, with $L=0$ if there are no tuples. A failure is final, since every match of the records must match these two sets.

For a successful comparison let $\Pi_1 u$ be the full answer and $T,T'$ the two sets of occurring tuples. Each generator of $\Pi_1$ permutes $T$, and $u$ maps $T$ bijectively to $T'$. Compute these permutations by evaluation and lookup. We may now use the members of $T$ themselves as points. In the disjoint union of the marker domain and $T$ encode a record by $\{c\}\sqcup Z$. This also records the marker when $Z$ is empty. Under $\Pi_1 u$ the encoding is injective and respects all the given actions. A second binary row comparison gives exactly the required maps. Lemma~\ref{lem:sections} applies to $\Pi_1$, and both auxiliary domains have size polynomial in the written input.
\end{proof}

We use \eqref{eq:explicit} repeatedly. Replacing $t$ by a fixed power of $t+2$ costs at most a fixed power of $\mathfrak q_t$. Thus $(\mathfrak q_t N)^{O(1)}$ calls of size $(\mathfrak q_t N)^{O(1)}$ have the same total bound if both estimates use the \emph{original} $N$. Between calls we keep compressed permutations on the original points and obtain fresh auxiliary actions from them.
\space
\section{One expansion of an invariant core}\label{sec:cores}

Where can we cut a graph before we know any of its isomorphisms? We want small boundaries on the components left by the cut. The part we separate may occupy nearly the whole graph, provided we can compare its possible maps by Section~\ref{sec:transport}.

\begin{definition}\label{def:piece}
A \emph{piece} $(G,S)$ is a nonempty connected induced graph $G$ with its original colors and an \emph{old boundary} $S$. Its \emph{interior} $V(G)\setminus S$ is nonempty and induces a connected graph. Isomorphisms of pieces preserve the boundary as a set. Each input component is a root with $S=\varnothing$.

An \emph{invariant core} $D$ contains $S$ and at least one interior vertex. Isomorphisms of pieces must take cores to cores. For each component $Z$ of $G-D$ put
\begin{equation}\label{eq:child}
                U_Z=N_G(Z),\qquad C_Z=(G[Z\cup U_Z],U_Z),
\end{equation}
where $N_G(Z)$ consists of the vertices outside $Z$ adjacent to some vertex of $Z$. The \emph{child} $C_Z$ has interior $Z$ and boundary $U_Z\subseteq D$.
\end{definition}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm]
  \filldraw[rounded corners=6pt,fill=Accent!7,draw=Accent!60]
    (-.7,-.62) rectangle (10.25,.46);
  \node[gi label,anchor=west] at (10.46,0) {$D$};
  \coordinate (s) at (0,0);
  \coordinate (a) at (1.95,0);
  \coordinate (b) at (5.9,0);
  \coordinate (c) at (9.5,0);
  \draw[gi edge] (s)--(a)--(b)--(c);
  \foreach \x/\y/\name/\lo/\hi in {3.92/1.42/1/a/b,3.92/-1.42/2/a/b,7.70/1.42/3/b/c}{
    \node[ellipse,draw=Ink,fill=white,minimum width=1.7cm,
      minimum height=.77cm,line width=.7pt,text=Ink] (z\name) at (\x,\y) {$Z_{\name}$};
    \draw[gi edge] (\lo)--(z\name) (z\name)--(\hi);
  }
  \node[gi root] at (s) {};
  \node[gi label,below=2pt] at (s) {$S$};
  \foreach \pt/\name in {a/u,b/v,c/w}{
    \node[gi point] at (\pt) {};
    \node[gi label,below=4.25pt,fill=Accent!7,inner sep=1pt] at (\pt) {$\name$};
  }
  \node[gi label,align=left] at (8.22,-1.38)
    {$U_{Z_1}=U_{Z_2}=\{u,v\}$\\[2pt]$U_{Z_3}=\{v,w\}$};
\end{tikzpicture}
\space
  \caption{A core $D$ with the old boundary $S$ marked by a diamond. Each oval denotes a component of $G-D$. Lines to an oval indicate the neighbors of the component in $D$.}
  \label{fig:attachments}
\end{figure}

\Needspace{5\baselineskip}
In Figure~\ref{fig:attachments} the first two components have the same boundary $\{u,v\}$. The third has boundary $\{v,w\}$ and shares just $v$ with each of them. Every child inherits the original vertex and arc colors. Its only boundary mark is the new one in \eqref{eq:child}. All vertices of the old boundary lie in $D$, where we can check the old mark in a single comparison.

Suppose there is just one component outside $D$ and it touches every vertex of $D$. Then \eqref{eq:child} gives us the very graph we started with. What has changed? The boundary of the child is now $D$. At least one vertex formerly in the interior has joined the boundary, and the interior is strictly smaller. We can therefore stop growing the core as soon as we have gained one interior vertex and bounded the sizes of the attachments.

For a first illustration take $D=\{x,y\}$ in Figure~\ref{fig:ends}, with no old boundary. Each child contains the two ends, the edge between them and one path with its leaf. Changing the order in which the paths are listed has no effect on this choice of $D$. In a graph with no distinguished vertices of high degree we shall use the same idea with a set determined by refinement.

\subsection{The vertices singled out by refinement}\label{sec:refinement}

\begin{definition}\label{def:closure}
Fix an integer $t\Ge5$ and a set $A$ of vertices called \emph{seeds}. Give each seed a separate name, retaining its old color and keeping seed names distinct from all other colors. Write $\gamma$ for the current vertex coloring and $\eta$ for the fixed coloring of oriented edges. One round of \emph{color refinement} retains the old color of $v$ and appends the multiplicities of the triples
\begin{equation}\label{eq:counts}
               \bigl(\gamma(w),\eta(v,w),\eta(w,v)\bigr),
                             \qquad w\in N_G(v).
\end{equation}
A \emph{small split} replaces each class of size between two and $t$ by singleton classes. Refine until the partition stops changing, perform a small split, and repeat until neither operation changes the partition. The vertices in final singleton classes form the \emph{closure} of $A$. For the ordinary closure $\cl_t(G,A)$ we use the uncolored graph, with colors constant before individualizing the seeds.
\end{definition}

For a coloring $\chi$ of all ordered pairs we also use $\cl_t(G,\chi,A)$. Here the graph on which we refine is complete. The old color of $v$ is $\chi(v,v)$ and the arc from $v$ to $w$ for $v\ne w$ has color
\begin{equation*}
                   \bigl(\mathbf 1_{\{v,w\}\in E(G)},\chi(v,w)\bigr).
\end{equation*}
This is the pair coloring convention of \citet[Section~3]{Neuen24topo}. In particular, nonneighbors contribute to the counts in this second calculation.

\begin{lemma}\label{lem:stable}
The final partition is the coarsest refinement of the starting partition stable under both operations. Closure is equivariant under isomorphisms, increases with the seed set and with $t$, and can be computed in polynomial time. For $D=\cl_t(G,A)$ we have
\begin{equation}\label{eq:idempotence}
           A\subseteq B\subseteq D\quad\Longrightarrow\quad
                              \cl_t(G,B)=D.
\end{equation}
The assertion holds also with a fixed pair coloring.
\end{lemma}
\begin{proof}
Suppose one partition refines another. Equal signatures for the finer partition imply equal signatures for the coarser one by summing the counts over the finer classes. Each finer part inside a part of size at most $t$ also has size at most $t$. Thus both operations preserve refinement order, and increasing $t$ can only refine the result of a split.

Any common stable refinement of the initial partition refines every successive partition by induction. This proves the first assertion and also shows that the order of operations does not matter if both are taken to stability. The rules are preserved by isomorphisms. Each proper change increases the class count, and we can store the signatures by sorting and assigning consecutive class indices. This proves the time bound. Adding seeds refines the starting partition. When they are taken from $D$ the first final partition is already a common stable refinement of the new starting partition. The two comparisons give \eqref{eq:idempotence}.
\end{proof}

\subsection{Maps on the classes}\label{sec:class-maps}

The two vertices of a split pair have different names on each side. There is no reason for the first name we happened to assign on one side to match the first name on the other. We therefore keep the names as a permutation domain. A genuine map in the following proposition is an isomorphism of the supplied relations whose restriction to the seeds lies in the prescribed family.

\begin{proposition}\label{prop:closure}
For either closure, let the allowed maps from the seeds $A$ to $A'$ form a coset $\Pi z$ with $\Pi\in\widehat\Gamma_t$. In time $(\mathfrak q_t N)^{O(1)}$ we can either reject, certifying that no genuine map exists, or return a coset of bijections between the two closures. Its group belongs to $\widehat\Gamma_t$, its maps respect the given seed family and it contains the restriction of every genuine map. Some of its maps may fail to extend even to the induced graphs on the closures.
\end{proposition}

\begin{proof}
Keep a coset of bijections between the names of the classes which occur. It must preserve class sizes and contain every class map induced by a genuine map. On the classes of seeds it must respect $\Pi z$. Initially impose the old vertex colors on the seed maps by Proposition~\ref{prop:explicit}. Check equality of the multiplicities of the fixed colors outside the seeds. Extend the surviving family by the unique correspondence of these fixed names. If the color test fails or a multiplicity differs, no genuine map is possible.

For a refinement round make a binary row for every new class. The first block has one marked position, the old name of the class. In the second block write the counts in \eqref{eq:counts}, indexed by old neighbor name and ordered pair of arc colors. Use one list of arc color pairs on both sides and a common bit width sufficient for the larger graph. The last block gives the size of the new class. The first two blocks distinguish the rows. An old name map acts on the first block and on the name indices in the second. It fixes the bit positions within each count and the whole last block.

Compare the two sets of rows by Proposition~\ref{prop:subsets}, using the copy of the original permutation points described after that proposition. Any genuine isomorphism induces a successful comparison. On success each generator and the representative give a bijection of the new names by row lookup. For the source group this lookup is a homomorphism, since the row action respects products. Its image belongs to $\widehat\Gamma_t$ by Lemma~\ref{lem:sections}. The size block preserves the sizes, and the first block tracks the old singleton names. In particular we have retained the condition at the seeds.

At a small split the old maps pair classes of the same size. Lift each generator and the representative by arbitrary bijections between the new names over paired classes. For an unsplit class there is only one new name. Adjoin on the source generators of
\begin{equation}\label{eq:split}
                    \prod_{C\,:\,2\Le |C|\Le t}\Sym(C),
\end{equation}
where $C$ ranges over the old classes being split. The new group projects onto the old group. A map in the kernel permutes names only within their own fibers, and all these permutations were adjoined in \eqref{eq:split}. This gives all lifts, regardless of the initial choices. The new group is an extension of the old one by the displayed product, so Lemma~\ref{lem:sections} applies again.

Run the same schedule of operations on the two sides. A proper change on only one side, or a failure of a name comparison, excludes every genuine map. At common stability the singleton names form an invariant set by size. Restrict the generators and representative to them. This gives the asserted coset as an image, with every genuine restriction still present. Each name domain has at most as many points as there are vertices, and the count arrays have polynomial length in the original input. Compress the generators at each round. The time bound now follows from \eqref{eq:explicit} and the polynomial number of rounds.
\end{proof}

If both closures contain all vertices, we can obtain the exact answer by checking the original colors and relations as strings on vertices and ordered pairs. Apply Proposition~\ref{prop:explicit}, using a separate symbol for a nonedge and including the given pair coloring when present. If only one closure is full, equivariance rules out every isomorphism respecting the prescribed seed family. For a short tuple we can try every possible image.

\begin{corollary}\label{cor:roots}
For $t\Ge5$ suppose $G$ admits a tuple of $\kappa$ distinct vertices whose ordinary $t$-closure is the entire graph. The set $\Iso(G,H)$ can be computed with bit complexity
\begin{equation*}
                   2^{O(\log^2(t+2)+\kappa\log(n+2))}(n+2)^{O(1)}.
\end{equation*}
If both graphs admit such tuples, both automorphism groups can be returned within this bound even on a negative instance.
\end{corollary}
\begin{proof}
Find one such tuple in $G$ by exhaustive search. Try every ordered image tuple of distinct vertices in $H$. Give Proposition~\ref{prop:closure} the unique map from the first tuple to the second. Discard a failed trial or an incomplete target closure. Otherwise test the original relations on all vertices, as above. Every isomorphism sends the fixed tuple to one of the tuples tried. Thus the union is exact, and \eqref{eq:merge} gives a single answer when the union is nonempty. The two tuple searches each require at most $(n+1)^\kappa$ trials. Self-comparisons give the last assertion.
\end{proof}

In a star with $s>t$ leaves, even after individualizing the center and $\kappa<s-t$ leaves, the remaining leaves form a single class too large to split. Here a single vertex, the center, suffices as a core. For a general proper closure even a genuine isomorphism of the induced graphs can fail to extend across a component outside them. We next explain how to keep the boundaries of those components small.

\subsection{Two consequences of excluding a subdivision}\label{sec:structural}

For the next construction we use the uncolored graph. On a nonempty connected graph $W$ run three-dimensional Weisfeiler--Leman refinement. Start each ordered triple with its equalities and adjacencies. At a round with colors $\xi$, retain the old color of $(u,v,w)$ and append the multiset
\begin{equation*}
         \bigl(\xi(a,v,w),\xi(u,a,w),\xi(u,v,a)\bigr),
                              \qquad a\in V(W).
\end{equation*}
The same $a$ is used in all three places. Sort the signatures in lexicographic order at each round, using a sorted list for a multiset. Assign consecutive names in this order. At the first stable partition write $\xi_\infty$ for the colors and put
\begin{equation}\label{eq:pair}
                       \chi_W(v,w)=\xi_\infty(v,w,w).
\end{equation}
A diagonal class consists of all vertices of a given occurring color $\chi_W(v,v)$. The ordered list of these classes is invariant under isomorphisms. There are at most $|V(W)|^3$ proper changes, with polynomial work per round.

\begin{proposition}\label{prop:structure}
Suppose $G$ excludes a subdivision of $K_h$.
\begin{enumerate}
\item For $t\Ge3h^3$, any ordinary closure $D=\cl_t(G,A)$ satisfies
\begin{equation}\label{eq:boundary}
                        |N_G(Z)|<h
              \qquad\text{for every component $Z$ of $G-D$}.
\end{equation}
\item There is an absolute $c_*$ such that, for $t\Ge c_*h^5$ and each nonempty connected induced subgraph $W$ of $G$, some diagonal class $X$ for \eqref{eq:pair} satisfies
\begin{equation}\label{eq:anchor}
             X\subseteq\cl_t(W,\chi_W,\{v\})\qquad\text{for every }v\in X.
\end{equation}
The first such class in color order is computable in polynomial time.
\end{enumerate}
\end{proposition}
\begin{proof}
The boundary bound is due to \citet[Theorem~4.1]{GNW23} in the form of \citet[Theorem~3.3]{Neuen24topo}. To see that the stopping convention is immaterial here, take $D$ itself as seed set in that statement. By \eqref{eq:idempotence} continuing both operations to stability yields precisely $D$ as singletons. Any earlier stopping point already has all these seeds as singletons and cannot have any other singleton. Thus the cited bound applies to this $D$.

The subgraph $W$ inherits the exclusion. Use equation~(1), Theorem~4.1 and Corollary~4.2 of \citet{Neuen24topo}, with the ordered pairs in \eqref{eq:pair} and the complete graph coloring of Section~\ref{sec:refinement}. Their threshold is an absolute multiple of $h^5$. Continuing refinement to joint stability preserves every singleton already obtained. We can test \eqref{eq:anchor} for every class by computing the closure from each of its vertices. Both the test and the class order are invariant under isomorphisms. The choice therefore singles out a whole class without choosing one of its members.
\end{proof}

The two parts of Proposition~\ref{prop:structure} will be used in reverse order. We first find a class in the connected interior. We then return to the whole graph of the piece, where the old boundary vertices must also be taken into account.

\subsection{One choice of a class}\label{sec:growing}

Fix $1\Le b\Le t$ with $t\Ge5$. Start at the connected components of both inputs. We ignore the original colors when choosing the cores and test them when extending a map.

\begin{definition}\label{def:rule}
In a piece $(G,S)$ put $W=G-S$. Choose the first diagonal class $X$ of $W$ satisfying \eqref{eq:anchor}. If none exists the construction fails. Form the ordinary closure
\begin{equation}\label{eq:expand}
                          D=\cl_t(G,S\cup X).
\end{equation}
For each component $Z$ of $G-D$ check $|U_Z|\Le b$. Continue on the children in \eqref{eq:child}. A failure anywhere discards this choice of parameters for both graphs.
\end{definition}

\begin{lemma}\label{lem:cores}
The construction terminates and on success gives invariant cores. It succeeds on graphs excluding a subdivision of $K_h$ for $b\Ge h-1$ and $t\Ge\max\{5,b,3h^3,c_*h^5\}$.
\end{lemma}
\begin{proof}
A marked isomorphism takes the connected interior to its counterpart. It preserves the coloring \eqref{eq:pair}, the order of the classes and the test \eqref{eq:anchor}. It therefore preserves $X$ and, by Lemma~\ref{lem:stable}, the closure \eqref{eq:expand}. This also determines how it carries the children to one another.

The interior splits as a disjoint union
\begin{equation}\label{eq:interior-partition}
           V(G)\setminus S=(D\setminus S)\ \sqcup\
                         \bigsqcup_{Z\text{ component of }G-D} Z .
\end{equation}
The first part contains $X$ and is nonempty. Every child thus has a strictly smaller interior, connected by construction. The child itself is connected since every vertex of $U_Z$ has a neighbor in $Z$. This proves termination.

Under the exclusion hypothesis both $W$ and the whole piece inherit the exclusion. At the stated thresholds Proposition~\ref{prop:structure} gives a class in $W$ and bounds every attachment in $G$ by $|U_Z|<h$. Thus neither test can fail.
\end{proof}

\subsection{Trying the image of one vertex}\label{sec:images}

The class may be large, but no vertex in it has yet been distinguished. In a comparison we may choose one vertex on the source side and try its possible images.

\begin{proposition}\label{prop:trials}
Given two pieces in successful trees and their selected classes, we can compute at most $n$ cosets of bijections between the cores covering the restrictions of all marked isomorphisms. Each source group belongs to $\widehat\Gamma_t$. The bit cost is $(\mathfrak q_t(n+2))^{O(1)}$.
\end{proposition}
\begin{proof}
Write $W'=H-S'$ and $X',D'$ for the target data. A discrepancy in the sizes of the boundaries, interiors, selected classes or cores permits the empty list by Lemma~\ref{lem:cores}. Otherwise fix $v\in X$. For each $v'\in X'$ apply Proposition~\ref{prop:closure} on the pair-colored interiors with the seed map $v\mapsto v'$. By \eqref{eq:anchor} the two closures contain $X$ and $X'$, respectively.

Discard a rejection. In a returned coset require $X$ to map onto $X'$ by comparing their indicator strings on the closures. Only then restrict its generators and representative to $X$. The resulting source group is an image of a subgroup and hence belongs to $\widehat\Gamma_t$.

Take the product with all bijections $S\to S'$. The two source domains are disjoint. At a root $S$ is empty, and elsewhere the boundary check at the parent gives $|S|\Le b\Le t$. Thus we can use the full symmetric group on $S$, specified by generators, and the product still belongs to $\widehat\Gamma_t$. Apply Proposition~\ref{prop:closure} to this seed family on the ordinary graphs of the pieces. By \eqref{eq:expand} each successful call gives a candidate on exactly the two cores.

Every marked isomorphism sends $v$ to some $v'$ tried above. Its restrictions survive both closure calculations and the intervening test. There are at most $|X'|\Le n$ choices, each requiring a bounded number of calls to Propositions~\ref{prop:explicit} and~\ref{prop:closure} on data of polynomial size. This proves the bound.
\end{proof}

Here $v\in X\subseteq D$, so different images of $v$ give disjoint cosets on $D$. We have no need to assume that their union is a coset or that the group generated by taking differences of their maps belongs to $\widehat\Gamma_t$. We next test extendibility within each coset separately.
\space
\section{Extending a map of the core}\label{sec:extension}

Take a map of the shaded set in Figure~\ref{fig:attachments}. The image of $v$ is used in all three components. Even if the third component permits many choices at $v$, it must accept the one made for the first two. To impose this requirement we shall transfer the results of comparisons between the children to conditions on one permutation of the core.

\subsection{The information at a boundary}\label{sec:rows}

In this section isomorphisms of pieces always preserve the old boundary as a set and all original colors. We use $C$ for a child and $U_C$ for its boundary, as in \eqref{eq:child}. Isomorphisms between two children refer to their own boundary marks.

\begin{lemma}\label{lem:extend}
Let $f:D\to D'$ be an isomorphism of the induced cores carrying $S$ onto $S'$. It extends to an isomorphism of the pieces if and only if the children admit a bijective pairing with isomorphisms inducing $f$ on every child boundary.
\end{lemma}
\begin{proof}
A piece isomorphism carries cores to cores by invariance. Hence it matches the components of their complements in the pieces and maps the neighborhood of each component onto the corresponding neighborhood. Its restrictions supply the child isomorphisms.

Conversely, two children meet only in the core, where the prescribed restrictions agree. The child maps send their disjoint interiors bijectively onto the disjoint target interiors. Their union with $f$ is a bijection. Each edge either lies in the core or has an end in a unique interior and lies in the corresponding child. This proves preservation of edges and their colors. The same reasoning for the inverse gives preservation of nonedges. All the old boundary marks were checked on the core.
\end{proof}

Assume for the moment that complete comparisons are available among the children, including comparisons of each child with itself. We want to extract exactly what these answers say on the boundaries. For a particular boundary of size $s$ it is convenient to start a map at the labels $\{1,\ldots,s\}$ and end it at the actual vertices. Relabeling acts on the left and vertex maps on the right.

\begin{definition}\label{def:row}
A \emph{row} on $U$ consists of a color, a group $\Theta\Le S_s$ given by generators, and a bijection $x:\{1,\ldots,s\}\to U$. Its value is the color together with the set of maps
\begin{equation}\label{eq:row}
                     \Theta x=\{\theta x:\theta\in\Theta\}.
\end{equation}
For a bijection $f:U\to U'$ the transported row has the same color and set of maps $\Theta xf$. The inverses of the maps in $\Theta x$ form the labeling coset $x^{-1}\Theta$ on $U$.
\end{definition}

A child's row is colored by its \emph{type}, the isomorphism class of the marked child among all children compared. Use one reference child $C_*$ for each type $\tau$, common to both graphs. Write $U_*$ for its boundary, choose $\delta:\{1,\ldots,s\}\to U_*$ and let $B_*$ be the group induced on $U_*$ by $\Aut(C_*)$. For each child $C$ of this type choose a stored isomorphism $a_C:C_*\to C$ with boundary map $\bar a_C$. Put
\begin{equation}\label{eq:coordinates}
              \Theta_\tau=\delta B_*\delta^{-1},\qquad
              x_C=\delta\bar a_C,\qquad
              \text{row of }C=\Theta_\tau x_C.
\end{equation}
The row carries color $\tau$. In particular $\Theta_\tau$ acts on the labels, even when different children have different sets of boundary vertices.

\begin{lemma}\label{lem:row}
The row of $C$ is independent of the witness $a_C$. A bijection $f:U_C\to U_{C'}$ extends to an isomorphism $C\to C'$ precisely when the types agree and
\begin{equation}\label{eq:extension}
                         \Theta_\tau x_C f=\Theta_\tau x_{C'}.
\end{equation}
For such an $f$ a lift and generators of the group fixing $U_C$ pointwise in $\Aut(C)$ can be obtained in polynomial time in the stored data.
\end{lemma}
\begin{proof}
All isomorphisms from $C_*$ to $C$ form $\Aut(C_*)a_C$. Restricting to $U_*$ and preceding each restriction by $\delta$ gives the whole row in \eqref{eq:coordinates}. This proves independence of the witness. An extension of $f$ sends this set onto the corresponding set for $C'$ by composition.

Conversely, for equal types the condition \eqref{eq:extension} says that $\theta=x_C f x_{C'}^{-1}$ belongs to $\Theta_\tau$. Lift $\delta^{-1}\theta\delta$ to an element $u\in\Aut(C_*)$ by the restriction homomorphism. The required isomorphism is
\begin{equation*}
                         a_C^{-1}u a_{C'}: C\longrightarrow C'.
\end{equation*}
Indeed its boundary map is $x_C^{-1}\theta x_{C'}=f$. All lifts differ on the source by the kernel of restriction to $U_C$. Compute it as the pointwise stabilizer using Section~\ref{sec:permutation}.
\end{proof}

In Figure~\ref{fig:ends}, for this illustration take $D=\{x,y\}$. Every child consists of one path with its leaf and the two endpoints with their common edge. They have the same marked type. Label the endpoint nearer the leaf by one and the other endpoint by two. No automorphism of a child exchanges its endpoints, so the group on these two labels is trivial. The two rows are the two possible placements of label one, with multiplicities $r$ and $s$. In larger examples it is the whole coset in \eqref{eq:row} which has a multiplicity.

For each occurring boundary $U$ form the multiset $\cB_U$ of rows of the children having exactly that boundary. For $U$ and $U'$ on the two sides put
\begin{equation}\label{eq:admissible}
       \cA(U,U')=\{f:U\to U'\ \text{bijective}:\cB_U^f=\cB_{U'}\}.
\end{equation}
Take the family to be empty for unequal sizes. For equal sizes it is a transporter of multisets under all bijections of the two sets and hence is empty or a coset.

\begin{corollary}\label{cor:admissible}
A map $f$ belongs to $\cA(U,U')$ exactly when it extends simultaneously to a matching of all the children on $U$ with all those on $U'$. Given $f$ in this family one can construct a matching and all the required individual lifts in polynomial time in the stored data.
\end{corollary}
\begin{proof}
Group the transported rows and target rows by type and equality of their cosets. For a fixed type equality reduces to the membership test in Lemma~\ref{lem:row}. Equal multiplicities permit a pairing inside each group of rows. The lemma gives a lift for every paired child, and they agree on $U$. Conversely any such matching gives the equality of multisets.
\end{proof}

Computing \eqref{eq:admissible} for all possible maps at once is the remaining local problem. We first calculate how often we must solve it and what happens to its answer.

\subsection{One condition at every boundary}\label{sec:extend-table}

Call a coset from Proposition~\ref{prop:trials} a \emph{trial}. We need two properties of the trials. Each source group belongs to $\widehat\Gamma_t$, and every restriction of an isomorphism to the core occurs in at least one trial. We shall use the first property within a trial and the second only when the trials have been solved.

Let $\cU$ and $\cU'$ be the sets of distinct boundaries of children. A trial need not yet carry one such set onto the other. In Figure~\ref{fig:attachments} the boundaries are $\{u,v\}$ and $\{v,w\}$. The pair $\{u,w\}$ has the same size, but no child attaches there. We must match the sets of boundaries before using them to index a permutation action.

\begin{lemma}\label{lem:align}
In $(\mathfrak q_t N)^{O(1)}$ bit operations one can retain exactly the maps in a trial which are isomorphisms of the induced cores respecting the old marks and carrying $\cU$ onto $\cU'$. In a nonempty answer $\Pi f$, the group $\Pi$ acts on $\cU$ and $f$ induces a bijection from $\cU$ to $\cU'$.
\end{lemma}
\begin{proof}
Compare the vertex colors together with the old boundary indicator, and compare adjacency with the original arc colors on ordered pairs. These are string comparisons in Proposition~\ref{prop:explicit}. The family left after these tests acts on the core vertices. Apply Proposition~\ref{prop:subsets} to the two sets of subsets, pulling back the target by the current representative. The solution group fixes the set of source boundaries. Compute its action by evaluating each generator on each subset and looking up the resulting subset. The same calculation gives the map induced by $f$. With no children on either side only the graph and old mark tests are needed.
\end{proof}

The elements of $\Pi$ permute the source boundaries. To test a map $gf$ we can therefore use a table with \emph{both} indices on the source. The map $f$ still acts within the second boundary.

\begin{proposition}\label{prop:boundary-table}
Let $\Pi f$ be a nonempty answer in Lemma~\ref{lem:align}. Given the families \eqref{eq:admissible}, form the table on $\cU$ with entries
\begin{equation}\label{eq:boundary-table}
       T_{UV}=\{g\in \Pi:U^g=V,\ (gf)|_U\in\cA(U,V^f)\}.
\end{equation}
It is compatible. Its solutions followed by $f$ are exactly the maps in $\Pi f$ extending to isomorphisms of the pieces. Constructing and solving the table costs $(\mathfrak q_t N)^{O(1)}$ bit operations for $|U|\Le b\Le t$.
\end{proposition}
\begin{proof}
An empty family gives an empty entry. Otherwise write $\cA(U,V^f)=K\sigma$. Pull the target back along $f^{-1}$, so that the required coset on $U$ becomes $K\sigma f^{-1}$ with target $V$. Lemma~\ref{lem:small-restriction} now enforces both conditions in \eqref{eq:boundary-table} at once. The answer retains all choices in $\Pi$ with the same restriction to $U$.

Take $g\in T_{UV}$, $h_1\in T_{WV}$ and $k\in T_{WY}$. The restrictions of $gf,h_1f,kf$ transport the corresponding lists of rows. Follow the first map from $U$ to $V^f$, the inverse of the second from $V^f$ to $W$, and the third from $W$ to $Y^f$. Their composite is the restriction of
\begin{equation*}
                      (gf)(h_1f)^{-1}(kf)=g h_1^{-1}k f.
\end{equation*}
It takes $\cB_U$ to $\cB_{Y^f}$. Since $U^{g h_1^{-1}k}=Y$, this proves the rectangle condition \eqref{eq:rectangle}.

A solution $g$ uses the same $gf$ on the whole core. Distinct source boundaries have distinct images, so the matchings of Corollary~\ref{cor:admissible} together pair all the children. Even on an intersection of two boundaries their maps agree, being restrictions of $gf$. Lemma~\ref{lem:extend} gives the extension. Conversely, an extension supplies the required matching at every $U$, so $g$ solves the table.

The subgroup $\Pi$ remains in $\widehat\Gamma_t$. There are only as many indices as there are distinct occurring boundaries. The entries are computed on the original core and compressed there, and Proposition~\ref{prop:explicit} solves the resulting table once. This gives the stated cost.
\end{proof}

For example, the row for $\{u,v\}$ in Figure~\ref{fig:attachments} imposes both child conditions at that boundary. The row for $\{v,w\}$ has a different list. One could find a witness for each row separately without learning whether their values at $v$ agree. The shared element $g$ in \eqref{eq:boundary-table} enforces this agreement even when $g$ moves both boundary names.

\subsection{Recovering the automorphisms}\label{sec:recover}

Knowing all the restrictions to the core still leaves the freedom to interchange whole children and to move points inside each child. In particular, a calculation giving just the image on the core can miss a symmetric group of arbitrarily large degree.

\begin{proposition}\label{prop:recover}
Given complete child comparisons and the exact extendible core maps of each trial, one can compute a complete piece comparison in time polynomial in the written answers and the graphs. Self-comparison gives generators of the full automorphism group.
\end{proposition}
\begin{proof}
Take the union of the successful core cosets. By coverage and Proposition~\ref{prop:boundary-table} it is precisely the restriction of the isomorphism set. An empty union rejects the comparison. Otherwise the core is invariant, so the source automorphism group acts on it, and \eqref{eq:iso} shows that the union is a coset of the image group. Use Lemma~\ref{lem:merge} to compute it. No condition on the composition factors of the merged group is required.

For any one map in this image coset, pair the transported rows with the target rows and lift the boundary maps by Corollary~\ref{cor:admissible}. Combine the lifts with the core map by Lemma~\ref{lem:extend}. For a comparison with itself, lift each generator of the image group in this way. For different pieces first lift one successful core map $z$ to a witness. For each generator $u$ of the source image, lift $uz$ as well. The latter lift followed by the inverse of the witness induces $u$. This gives lifts of a generating set in both cases. They need not respect products, since we shall adjoin generators of the entire kernel.

An automorphism fixing the core pointwise can permute children only within classes of equal boundary, type and row. Conversely, two children in one such class admit an isomorphism fixing the boundary pointwise by \eqref{eq:extension}. Use this isomorphism in one direction and its inverse in the other, fixing the rest of the piece. Lemma~\ref{lem:extend} gives an automorphism inducing the transposition. Exchanges with one chosen child per class generate the product of the symmetric groups.

After composing with these exchanges, any element of the kernel can be made to fix each child setwise. On each child it belongs to the pointwise boundary stabilizer of Lemma~\ref{lem:row}. Extend generators of these stabilizers by the identity outside their own children. Their supports lie in disjoint interiors. They generate all the remaining kernel elements. Thus the exchanges and the extended generators, together with the lifts of the image generators, generate the full automorphism group. Compress this list as in Section~\ref{sec:permutation}. For two isomorphic pieces the automorphisms of the first, followed by the witness already constructed, give every isomorphism.
\end{proof}

For $B_{r,s}$ the pointwise stabilizer of the two endpoints has order $r!\,s!$. Each path has a unique map to any path of the same orientation once its ends are fixed. An exchange of the endpoints is possible exactly when $r=s$, in which case reversing the paths in matched pairs gives a second coset. Thus the groups in Figure~\ref{fig:ends} have orders $3!=6$ and $2(2!)^2=8$ respectively. The boundary $\{x,y\}$ here illustrates the reconstruction. The rule in Definition~\ref{def:rule} is free to choose a larger core.

\subsection{The number of piece comparisons}\label{sec:assembly}

The order of the calculations affects the bound. If testing a possible map on a core started new calls on all the children, even the polynomial number of choices in Proposition~\ref{prop:trials} could be paid at every depth of a tree. We construct both trees in Definition~\ref{def:rule} before any comparison.

\begin{lemma}\label{lem:pool}
Each input gives at most $n$ pieces. There is an order on the pairs of pieces in which all required child comparisons come first, independently of the trials. The stored answers have polynomial total length in $n+2$.
\end{lemma}
\begin{proof}
At each root the interior is a whole connected component. Iterate \eqref{eq:interior-partition} from the roots. The sets $D\setminus S$, one per piece, partition the input vertices. Each contributes at least one vertex, however often that vertex may reappear on a boundary. Even if the construction stops early, we have the same count by keeping the unprocessed interiors as parts of the partition.

Pool the pieces of both inputs and order all pairs by the larger of the two interior sizes. At a given size compute the self comparisons first. Every child needed in a comparison of maximum interior size $j$ has fewer than $j$ interior vertices. We have therefore compared the children on the same side as well as those on opposite sides. Their types and one reference per type are available. Lemma~\ref{lem:row} allows any common choice of references.

For each positive comparison keep one witness and compressed generators on at most $n$ vertices. A negative comparison needs only an empty indication. The original pieces, their selected classes and these answers have polynomial total length. The lists of guesses and the auxiliary actions used in a comparison need not be stored for its parent.
\end{proof}

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:assembly}
Suppose the construction in Definition~\ref{def:rule} succeeds on both graphs with $1\Le b\Le t$ and $t\Ge5$. Suppose also that complete comparison of two multisets of colored rows on at most $b$ points costs $F(b)N^{O(1)}$ bit operations. The bit complexity of computing the two automorphism groups and the full isomorphism answer is then
\begin{equation}\label{eq:assembly}
                  \bigl(F(b)+\mathfrak q_t^{O(1)}\bigr)(n+2)^{O(1)},
\end{equation}
with absolute polynomial exponents.
\end{proposition}
\begin{proof}
Use the order of Lemma~\ref{lem:pool}. Reject unequal interior sizes or unequal old boundary sizes. Otherwise compute \eqref{eq:admissible} once for each pair of actual boundaries of equal size. The row lists come from the stored child answers in \eqref{eq:coordinates}. The comparison uses only groups on the labels, with the number of labels bounded by $b$. On a boundary of size $s$ use the local parameter $\max(5,s)$ in \eqref{eq:size}, independently of the refinement threshold $t$. Compression to at most $(s+1)^2$ generators on the boundary is included in the list comparison. Both the number of calls and the size of each written list are polynomial in $n+2$. Only the compressed results are used in the trials. Thus the entire contribution of the list comparisons is at most $F(b)(n+2)^{O(1)}$.

Apply Proposition~\ref{prop:trials} and Lemma~\ref{lem:align}, and solve \eqref{eq:boundary-table} in each surviving trial. The tables and induced actions have polynomial size in $n+2$, apart from charging $t$ by value, which is absorbed in $\mathfrak q_t^{O(1)}$. A leaf has an empty table. Proposition~\ref{prop:recover} completes the calculation for this pair. The polynomial number of trials and pairs gives the other term of \eqref{eq:assembly}. Induction on the larger interior size proves that every stored comparison is exact.

It remains to match the connected components. Equal multiplicities of the root types give a witness by pairing components and using the stored maps. On each graph separately take generators within the components and exchanges of isomorphic components, extending these permutations by the identity elsewhere. The exchanges can be obtained from one isomorphism and its inverse as in Proposition~\ref{prop:recover}. They realize all permutations of components of the same type, and the component groups generate the kernel. Compress the generators on each graph separately to at most $(n+1)^2$ permutations, as in Section~\ref{sec:permutation}. This gives both automorphism groups whether or not the multiplicities agree. In particular unequal input orders cause no loss of either answer. With no components take the trivial group and use the empty map when both inputs are empty.
\end{proof}

The same boundary answers serve every trial. Thus if the number of trials and their construction cost both increase by a factor $2^{O(\alpha)}$, only the second term in \eqref{eq:assembly} acquires that factor. The number of children over a boundary still enters the size of a list. We turn to the question of keeping it out of the parameter factor $F(b)$.
\space
\section{Comparing the labelings that occur}\label{sec:labelings}

For this section forget the graphs from which the rows arose. On each of two $b$-point sets $U,U'$ we are given a multiset of rows as in Definition~\ref{def:row}. There may be more rows than points, with different groups on the labels. We seek all bijections $U\to U'$ carrying the first multiset to the second. One could introduce a permutation of the rows and search for it together with the map on points. We will see exactly where the number of rows enters the time bound for this approach.

\subsection{Rows with the same group on labels}\label{sec:batches}

The group on labels can be read from the row itself. If $C=\Theta x$, then
\begin{equation*}
                         \{uv^{-1}:u,v\in C\}=\Theta.
\end{equation*}
Composing every map in $C$ on the right by the same bijection leaves all these products unchanged. Thus equality of the actual subgroups on $\{1,\ldots,b\}$ is necessary. Knowing the conjugacy class alone would forget which labels can be permuted.

\begin{lemma}\label{lem:batches}
It suffices to compare sets of distinct rows with one color and one group $\Theta$ on labels. Apart from these comparisons the cost for a complete answer is $(\mathfrak q_b N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Group the rows on both sides by color and subgroup. Test equality of subgroups by membership of the generators in both directions. For the same subgroup, $\Theta x=\Theta y$ if and only if $xy^{-1}\in\Theta$. Combine equal rows by adding their multiplicities in binary, discard zero totals and include the remaining totals as fixed colors. Rows of one resulting color and group form a batch.

The argument above shows that every solution must pair the corresponding batches. A missing batch or different cardinalities reject the comparison. Conversely, a map carrying every batch onto its counterpart preserves all rows with the prescribed multiplicities. Identify the point sets with $\{1,\ldots,b\}$ using any two fixed coordinates. Intersect the complete answers to the batch problems inside $S_b$ by Proposition~\ref{prop:explicit} with $t=\max(5,b)$, and restore the point coordinates. All preparations are polynomial in the written input and there are at most as many intersections as rows. If both lists are empty every bijection is allowed. For $b\Le1$ use the unique bijection directly.
\end{proof}

\subsection{Two preliminary estimates}\label{sec:preliminary}

Inverting the maps of a batch gives a collection of labeling cosets $x^{-1}\Theta$, all with the same group on labels. This is the setting of the canonization algorithm of \citet[Problem~3.19, Definition~5.10 and Theorem~5.11(2)]{WiebkingDiss}. Here a canonical labeling coset consists of one labeling preceded by all automorphisms of the object, and the coset is equivariant under isomorphisms.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:baseline}
Let $k_0$ be the largest orbit size of any one of the groups on the labels and $m$ the largest number of distinct rows in a batch. Take both numbers to be zero for empty lists. The bit complexity of complete transport of the two multisets is
\begin{equation}\label{eq:baseline}
             2^{O(\log^2(b+2)+\min\{k_0,\log^2(m+2)\})}N^{O(1)},
\end{equation}
in particular at most $2^{O(b+1)}N^{O(1)}$.
\end{proposition}
\begin{proof}
Apply the cited algorithm to the inverted rows of one batch on each side. Its orbit parameter is measured in $\Theta$, so the two calls cost $2^{O(k_0)}N^{O(1)}$. Let $\lambda:U\to\{1,\ldots,b\}$ and $\lambda':U'\to\{1,\ldots,b\}$ belong to the returned cosets. Compare the labeled objects by membership as in Lemma~\ref{lem:batches}. Invariance of the canonical labeling coset gives equal labeled objects for isomorphic batches. Equality gives the witness $\lambda(\lambda')^{-1}$, and the group in the first coset is the full automorphism group on $U$.

For the other bound use common coordinates. For batches of size $s$ with representatives $x_i$ and $y_j$, let $S_b\times S_s$ act on $\{1,\ldots,s\}$ through the second factor. The entry for $i,j$ is
\begin{equation}\label{eq:row-table}
              T_{ij}=\{(f,\sigma): f\in x_i^{-1}\Theta y_j,\ i^\sigma=j\}.
\end{equation}
The first condition is precisely $\Theta x_i f=\Theta y_j$. Its solutions form a coset of $x_i^{-1}\Theta x_i$. In the rectangle condition the two intermediate representatives cancel, since
\begin{equation*}
         (x_i^{-1}\Theta y_j)(x_{i'}^{-1}\Theta y_j)^{-1}
                    (x_{i'}^{-1}\Theta y_{j'})=x_i^{-1}\Theta y_{j'}.
\end{equation*}
The second condition is a point transporter and satisfies the same rule. A solution of the table consists of one point map and a permutation pairing the rows under it. Project the complete answer to the first factor. By Lemma~\ref{lem:sections} and Proposition~\ref{prop:explicit} the parameter can be taken to be $\max(5,b,s)$. The cost is at most $(\mathfrak q_b\mathfrak q_m N)^{O(1)}$.

Choose between the two algorithms by comparing $k_0$ with $\lceil\log(m+2)\rceil^2$. Intersect the results for all batches by Lemma~\ref{lem:batches}. This proves \eqref{eq:baseline}, since $k_0\Le b$.
\end{proof}

The second method would suffice if every batch had size polynomial in $b+2$. In \eqref{eq:row-table} the large symmetric group comes from allowing any permutation of the rows at the outset. Our next construction makes the action on the successive names of rows a consequence of the action on $U$.

\subsection{Occupied cosets}\label{sec:parents}

Work in one nonempty batch of equal size on the two sides. Replace $\Theta$ temporarily by a group $R$ with $\Theta\Le R\Le S_b$. Each row $\Theta x$ now has a coarser name $C=Rx$, called its \emph{parent}. Keep only the parents which occur, with multiplicities counting the original rows over them. At $R=S_b$ there is just one parent on each side and all bijections of the points match the two lists. At $R=\Theta$ they are the original lists. At intermediate stages we keep the exact answer $\Pi f$ for the two multisets of parents. The group $R$ acts on the labels. The group $\Pi$ acts on the source points and maps the occupied parents among themselves.

For example, take the point set $\{u,v,w,z\}$, four labels and $\Theta=\langle(1\,2)\rangle$. Take $R$ to be the full setwise stabilizer of $\{1,2\}$ in $S_4$. A parent specifies the unordered pair of points bearing labels one and two. Within a parent, the image of label three determines the row. In Figure~\ref{fig:parents} there are two choices for this image over $\{u,v\}$, and just one over $\{v,w\}$. Although label three could have been assigned to $u$ over $\{v,w\}$, that row is absent from the list.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,
  parent/.style={rounded corners=3pt,minimum width=1.85cm,minimum height=.78cm,
           fill=Accent!8,draw=Accent!80,text=Ink,font=\small},
  child/.style={circle,draw=Ink,line width=.6pt,fill=white,
           text=Ink,minimum size=.6cm,inner sep=1pt,font=\small}]
  \foreach \x/\bp/\cp/\first/\second/\third in
    {0/{u,v}/{v,w}/w/z/z,9.7/{v',w'}/{u',w'}/z'/u'/z'}{
    \pgfmathsetmacro{\d}{\x==0?1:-1}
    \begin{scope}[shift={(\x,0)}]
      \node[parent] (p) at (0,0) {$\{\bp\}$};
      \node[parent] (q) at (0,-1.95) {$\{\cp\}$};
      \node[child] (i) at (2.55*\d,.57) {$\first$};
      \node[child] (j) at (2.55*\d,-.57) {$\second$};
      \node[child] (k) at (2.55*\d,-1.95) {$\third$};
      \draw[gi edge] (p)--(i) (p)--(j) (q)--(k);
    \end{scope}
  }
  \draw[gi arrow] (2.88,.53)--(6.81,-.53);
  \draw[gi arrow,preaction={draw=white,line width=3.5pt,-}] (2.88,-.53)--(6.81,.53);
  \draw[gi arrow] (2.9,-1.95)--(6.79,-1.95);
  \node[gi label] at (4.85,1.11) {$u\mapsto v',\quad v\mapsto w',\quad w\mapsto u',\quad z\mapsto z'$};
\end{tikzpicture}
\space
  \caption{Occupied parents on two four-point sets. A rectangle gives the images of labels one and two as a set. Each adjacent circle gives the image of label three in one row. Arrows show the images of the rows under the displayed bijection.}
  \label{fig:parents}
\end{figure}

In this example we can refine the parent by marking one letter. For a general group we may need more than one refinement. It suffices at each stage to distinguish some of the cosets within a parent without separating two representatives of the same row.

\begin{definition}\label{def:mark}
For $\Theta<R$ a \emph{mark} is a subset of an explicit $R$-set $\Omega$, or a set of ordered tuples in $\Omega$, such that
\begin{equation}\label{eq:mark}
                    \Theta\Le J=\Stab_R(Z)<R,
\end{equation}
where $Z$ denotes the marked subset or tuple set. We require the domain, the action of the generators and the total written length of $Z$ to be bounded by $(\mathfrak q_b N)^{O(1)}$ in terms of the original input. A subset can be read as a set of one-letter tuples.
\end{definition}

The mark in the example is $\{3\}$ in the natural action of $R$ on the labels. Its stabilizer is already $\Theta$. We could have used $\{4\}$ instead. What matters for \eqref{eq:mark} is the partition of the maps it induces, with the same choice used for the two inputs.

\subsection{Coordinates within a parent}\label{sec:coordinates}

Choose a representative $\rho_C\in C$ independently for each occupied parent on each side. It maps the label set onto the point set. If a current map $g$ carries $C$ to $C^g$, the permutation of the labels seen in these coordinates is
\begin{equation}\label{eq:local}
                          k_C(g)=\rho_C g\rho_{C^g}^{-1}\in R.
\end{equation}
Indeed $R\rho_Cg=R\rho_{C^g}$. This holds for $g\in \Pi$ and for the representative $f$ between the point sets.

\begin{lemma}\label{lem:coordinates}
Within a parent $C=Rx$ the finer cosets have the injective encoding
\begin{equation}\label{eq:encode}
                        Jx\longmapsto \bigl(C,Z^{x\rho_C^{-1}}\bigr).
\end{equation}
A map $g$ transports this record by moving the parent name to $C^g$ and acting on its mark by $k_C(g)$.
\end{lemma}
\begin{proof}
For $x,y\in C$ the two local permutations lie in $R$ and
\begin{equation*}
             (x\rho_C^{-1})(y\rho_C^{-1})^{-1}=xy^{-1}.
\end{equation*}
Thus equality of the marks is equivalent to $xy^{-1}\in J$, or $Jx=Jy$. Replacing $x$ by $\theta x$ with $\theta\in\Theta$ leaves the record unchanged. Distinct parents have different first coordinates. For successive maps $g,u$ the intermediate choice of coordinates cancels in \eqref{eq:local}, giving
\begin{equation}\label{eq:composition}
                 k_C(gu)=k_C(g)k_{C^g}(u),\qquad
                 \bigl(Z^{x\rho_C^{-1}}\bigr)^{k_C(g)}
                          =Z^{xg\rho_{C^g}^{-1}}.
\end{equation}
These identities show that the test on point maps is independent of the representatives.
\end{proof}

\begin{proposition}\label{prop:step}
Given a mark and the exact transporter for the multisets of $R$-parents, one can compute $J$ and the exact transporter for the multisets of $J$-parents in $(\mathfrak q_b N)^{O(1)}$ bit operations.
\end{proposition}
\begin{proof}
Compute the stabilizer $J$ of $Z$ in $R$ by Proposition~\ref{prop:explicit} for a subset or by Lemma~\ref{lem:records} for a set of tuples with a single fixed marker. The group $R$ is given on $b$ labels, so the parameter $\max(5,b)$ suffices regardless of $|\Omega|$. An empty answer at $R$ is final. Any match at $J$ gives a match at $R$ by replacing each finer coset by its unique parent and adding multiplicities. Henceforth let $\Pi f$ be the nonempty answer at $R$.

Make a disjoint copy of $\Omega$ for each occupied parent and give the parent a separate marker. For every generator of $\Pi$ and for $f$, find the image of each parent by membership in $R$. Evaluate \eqref{eq:local} on the corresponding copies using constructive membership in $R$. The first identity of \eqref{eq:composition} gives a group action on the source copies and the required map to the target copies. The markers move by the parent bijection.

For every original row write the record \eqref{eq:encode} in the copy over its parent. Compare the two multisets of records in $\Pi f$ by Lemma~\ref{lem:records}. The second identity of \eqref{eq:composition} and injectivity give equivalence with the comparison at $J$. This comparison retains the answer on the $b$ original points, including any kernel of the action on the copies. There are at most as many copies and records as original rows, and all evaluations take polynomial time in the explicit data. In particular we have not listed the cosets of $J$ in $R$.
\end{proof}

\subsection{The first chief factor that suffices}\label{sec:supplement}

A point stabilizer can give \eqref{eq:mark} if $\Theta$ fixes a point moved by $R$. For a transitive $\Theta$ we must look elsewhere. A chief series locates a section of $R$ in which there is a prescribed proper subgroup supplemented by a minimal normal subgroup.

Take a chief series $1=R_0<\cdots<R_c=R$ normal in $R$, and choose the least $i$ with $\Theta R_i=R$. As $\Theta<R$, we have $i\Ge1$. Put
\begin{equation}\label{eq:layer}
 K=R/R_{i-1},\qquad M=R_i/R_{i-1},\qquad
 P_0=\Theta R_{i-1}/R_{i-1},\qquad L_0=M\cap P_0.
\end{equation}
Thus $M$ is minimal normal in $K$, $P_0<K$ and $K=P_0M$. In particular $L_0<M$, since otherwise $P_0$ would contain all of $K$. The subgroup $P_0$ normalizes $L_0$. We call $P_0$ the supplement.

\begin{lemma}\label{lem:supplement}
The map $\pi:R\to K$ and generators of $P_0$ and $M$ in \eqref{eq:layer} can be computed in polynomial time in the written permutation data. A mark of the required size in a $K$-action which is fixed by $P_0$ and moved by some element of $M$ gives \eqref{eq:mark}.
\end{lemma}
\begin{proof}
Compute the series by Section~\ref{sec:permutation}. For each term compare the order of the group generated by $\Theta$ and $R_i$ with $|R|$. Once the first such term is found, reduce the generators of $R,\Theta,R_i$ modulo $R_{i-1}$. Pull back the action on the mark $Z$ along $\pi$. Then $J=\pi^{-1}(\Stab_K(Z))$ contains $\Theta$ and misses every lift of an element moving $Z$.
\end{proof}

A minimal normal subgroup of a finite group is a direct product of isomorphic simple groups \citep[Lemma~4.2]{YCL}. When $M$ is elementary abelian the supplement fixes an origin in an affine space. We first show how to specify that origin economically. For a product of nonabelian simple groups the projections of $L_0$ will explain why a short search for a mark succeeds. We need no generators for the intersection itself.
\space
\section{Linear forms on an elementary abelian factor}\label{sec:linear}

Consider $r$ pairs of points, where $r\Ge3$ is odd. Permute the pairs arbitrarily and flip any even number of them. Recording each flip by a one in its coordinate gives the group $V\rtimes S_r$ with
\begin{equation*}
               V=\{x\in\F_2^r:x_1+\cdots+x_r=0\}.
\end{equation*}
The module $V$ is simple. Any nonzero vector in it has unequal entries somewhere, since the all-one vector has odd weight. Adding its image under a transposition of two unequal entries gives a vector of weight two. The permutations of that vector span $V$.

The complement $S_r$ has index $2^{r-1}$. In the action on $V$ it is the stabilizer of the origin. To specify the origin we could distinguish one point in a domain of $2^{r-1}$ points. But the coordinate forms $\lambda_i:x\mapsto x_i$ comprise an orbit of just $r$ forms. They span the dual even though their sum is zero. For each $i$ mark the equation $\lambda_i(x)=0$ out of the two possible equations for that coordinate. Translation by a vector changes the marked right sides precisely in its support, as Figure~\ref{fig:equations} illustrates. Thus the same stabilizer can be obtained on $2r$ points.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,
  eqpt/.style={circle,draw=Ink!70,fill=white,minimum size=.56cm,
    inner sep=0pt,font=\small,text=Ink,line width=.55pt},
  chosen/.style={eqpt,fill=Accent,draw=Ink,text=white,line width=.8pt}]
  \foreach \dx/\valuex in {0/{0},7.85/{(1,1,0,0,0)}}{
    \begin{scope}[shift={(\dx,0)}]
      \foreach \i in {1,2,3,4,5}{
        \pgfmathsetmacro{\xx}{(\i-1)*1.04}
        \node[gi label] at (\xx,.65) {$\lambda_{\i}$};
        \draw[gi rule] (\xx,0)--(\xx,-.94);
        \pgfmathtruncatemacro{\bit}{(\dx>0)&&(\i<3)}
        \ifnum\bit=0
          \node[chosen] at (\xx,0) {$0$};
          \node[eqpt] at (\xx,-.94) {$1$};
        \else
          \node[eqpt] at (\xx,0) {$0$};
          \node[chosen] at (\xx,-.94) {$1$};
        \fi
      }
      \node[gi label] at (2.08,-1.65) {$x=\valuex$};
    \end{scope}
  }
  \draw[gi arrow] (4.94,-.47)--(7.05,-.47);
  \node[gi label] at (6,-.09) {$+e_1+e_2$};
\end{tikzpicture}
\space
  \caption{The two equations for each coordinate form when $r=5$. Filled circles indicate the right sides at the origin and after translation by the sum of the first two coordinate vectors.}
  \label{fig:equations}
\end{figure}

We shall use this construction on the elementary abelian factor $M$ in \eqref{eq:layer}. We first derive the action on the equations. It will then be clear why we need an orbit of actual forms and why an orbit of one-dimensional subspaces alone would leave a problem.

\subsection{Equations for a point}\label{sec:affine}

Suppose $M$ is elementary abelian of exponent $p$. The subgroup $L_0$ is normalized by $P_0$ and centralized by $M$. It is therefore normal in $K=P_0M$. By minimal normality of $M$ and $L_0<M$ we get $L_0=1$. In particular the given supplement $P_0$ is already a complement.

Write $M$ additively as a row space $V$ over $\F_p$, and $n_x$ for the group element with coordinate $x$. For each $g\in K$ write $g=y n_{a_g}$ uniquely with $y\in P_0$. Define $D_g$ by $n_{xD_g}=y^{-1}n_x y$. Right multiplication on the cosets of $P_0$ gives
\begin{equation}\label{eq:affine}
                  P_0 n_xg=P_0 n_{xD_g+a_g},\qquad
           D_{gh}=D_gD_h,\qquad a_{gh}=a_gD_h+a_h .
\end{equation}
These formulas can be computed on the original generating permutations of $R$. In the elementary abelian section, successively retain a generator outside the span of the preceding ones modulo the denominator. Each index increase is $p$, and constructive membership on the resulting basis gives coordinates by adding exponents modulo $p$ in the straight-line program. Conjugation gives the matrices. The generators of $\Theta$ act linearly, and those of $R_i$ act by translations. Together they generate $R$ by the choice of $i$ in \eqref{eq:layer}. Evaluate their actions on expressions for the generators of $R$. The denominator $R_{i-1}$ acts trivially.

For a set $\cL$ of nonzero linear forms spanning $V^*$ and invariant under the dual action, regard each $\lambda\in\cL$ as a column. The equation $x\lambda=c$ has a name $(\lambda,c)$ in $\cL\times\F_p$.

\begin{lemma}\label{lem:equations}
The affine action \eqref{eq:affine} induces the following right action on the equation names. The indicated mark $Z$ has stabilizer $P_0$ in $K$.
\begin{equation}\label{eq:equations}
      (\lambda,c)^g=(D_g^{-1}\lambda,c+a_gD_g^{-1}\lambda),
      \qquad Z=\{(\lambda,0):\lambda\in\cL\}.
\end{equation}
\end{lemma}
\begin{proof}
The transformed equation holds at $xD_g+a_g$ exactly when the old one holds at $x$. The first coordinate respects products by \eqref{eq:affine}. The total change of the right side under $g$ followed by $h$ is
\begin{equation*}
     a_gD_g^{-1}\lambda+a_hD_h^{-1}D_g^{-1}\lambda
                       =(a_gD_h+a_h)D_{gh}^{-1}\lambda.
\end{equation*}
Thus we have a right action. On the image of $Z$ the first coordinates still run through $\cL$. All right sides vanish exactly when $a_g$ annihilates $\cL$. Since the forms span $V^*$, this means $a_g=0$, or equivalently $g\in P_0$.
\end{proof}

For the rest of the construction, write $V=A/B$ with $A=R_i$ and $B=R_{i-1}$ normal in $R\Le S_b$. The linear action is conjugation by $R$. Any invariant subspace lifts to a normal subgroup between $B$ and $A$, so $V$ is a simple $\F_p R$-module. For $u=\dim_{\F_p}V$ we have
\begin{equation}\label{eq:dimension}
                  p^u\mid |R|,\qquad p\Le b,\qquad u\Le\log(b!).
\end{equation}
The orbit of any nonzero form spans the dual, since the annihilator of its span is an invariant proper subspace of $V$. Our task is to find one form whose orbit is small.

\subsection{Orders of eigenvalues}\label{sec:eigenvalues}

There is a useful restriction on the scalars that can occur in a conjugation action coming from permutations. The order of one permutation is the least common multiple of all its cycle lengths. For one eigenvalue we shall need only the orbit of a single ordered pair.

\begin{lemma}\label{lem:eigenvalues}
Let $A/B$ be an elementary abelian section of $S_b$ of exponent $p$. If $g\in S_b$ normalizes $A$ and $B$, then every eigenvalue of $g$ acting by conjugation on $A/B$ over $\overline{\F}_p$ has multiplicative order at most $b^2$. The same bound holds for the dual.
\end{lemma}
\begin{proof}
Take a Sylow $p$-subgroup $U$ of $A$. The index $[A:UB]$ divides $[A:U]$ and is a power of $p$, so $UB=A$. Write $U^g=g^{-1}Ug$. By Sylow conjugacy in $A$ choose $a\in A$ such that $U^a=U^{g^{-1}}$. Then $s=ag$ normalizes $U$. Conjugation by $a$ is trivial on $A/B$ since this quotient is abelian. Thus $s$ gives exactly the required action on the section.

Regard $U$ as permutation matrices on $W=\F_p^b$. In the algebra spanned by $U$ let $I$ be the span of the differences $w-1$ for $w\in U$. This is a two-sided ideal, since multiplying a difference by a group element gives a difference of two group elements. Conjugation by $s$ preserves $I$. To see that $I^b=0$, let $U$ act on the vectors of $W$. The number of fixed vectors is divisible by $p$ by orbit counting, and zero is fixed. Hence there is a nonzero fixed vector. Repeating this on successive quotients gives a basis in which all elements of $U$ are unitriangular. Hence $I$ is strictly triangular in that basis.

For $j\Ge1$ put $U_j=U\cap(1+I^j)$. These are subgroups since the ideals are nilpotent. We have $U_1=U$ and $U_b=1$. Consider the map
\begin{equation}\label{eq:augmentation}
                    U_j\longrightarrow I^j/I^{j+1},\qquad
                    w\longmapsto w-1+I^{j+1}.
\end{equation}
It takes products to sums, because the product of two differences lies in $I^{2j}\subseteq I^{j+1}$. Its kernel is $U_{j+1}$ and it commutes with conjugation by $s$.

The images $U_jB/B$ filter $A/B$. Each successive quotient is a quotient of $U_j/U_{j+1}$. By \eqref{eq:augmentation} the latter is a subspace of a quotient of $s$-invariant matrix spaces, since additive subgroups over the prime field are subspaces. Characteristic polynomials multiply along invariant filtrations. Every eigenvalue on our section therefore occurs in the conjugation action on $\End_{\F_p}(W)$.

In the original permutation basis, conjugation by $s$ permutes the $b^2$ matrix units $E_{ij}$. On the span of any cycle of length $l$ its $l$th power is the identity. Thus each eigenvalue has order dividing some $l\Le b^2$, even when $p$ divides $l$. The dual has the reciprocal eigenvalues, of the same orders.
\end{proof}

\begin{corollary}\label{cor:scalars}
Let $E$ be a finite extension of $\F_p$ and let $0\ne f\in\Hom_{\F_p}(V,E)$. If the $E$-line $Ef$ has $s$ images under $R$, one can obtain a nonzero form in $V^*$ with at most $b^2s$ images.
\end{corollary}
\begin{proof}
For $g\in R$ let $D_g$ denote the matrix of conjugation on $V$, pulled back from the linear part of \eqref{eq:affine}. The action on forms is $f^g(x)=f(xD_g^{-1})$. The stabilizer of the line acts on it through a finite subgroup of $E^\times$. This subgroup is cyclic. A generator is realized by a single group element, so it is an eigenvalue on
\begin{equation*}
                  \Hom_{\F_p}(V,E)\simeq E\otimes_{\F_p}V^*.
\end{equation*}
Lemma~\ref{lem:eigenvalues} bounds its order by $b^2$. Thus the orbit of $f$ has at most $b^2s$ members. Choose a basis vector of $V$ on which $f$ is nonzero and take a prime-field coordinate of $E$ nonzero on that value. Composition with this coordinate commutes with the action on arguments. The resulting nonzero prime-field form has an orbit which is an image of the orbit of $f$.
\end{proof}

\subsection{Following one summand}\label{sec:one-summand}

We now find a line to which Corollary~\ref{cor:scalars} applies. We use the chief series construction of \citet[Section~7.2]{YCL}. We can follow one summand through each split, paying for the index of its stabilizer in the orbit estimate. The same choice will serve a second purpose in Appendix~\ref{sec:nonmodular-vectors}. There the translates of one projection will determine an entire vector.

A module is \emph{simple} if it is nonzero and has no proper nonzero invariant subspace. It is \emph{absolutely simple} if it remains simple over an algebraic closure. We use the deterministic field and matrix algebra algorithms of \citet[Proposition~5.13, Corollary~5.14 and Proposition~5.16]{YCL}. In particular, the decomposition of a semisimple algebra, the extraction of simple submodules and the conversion to coordinates over an endomorphism field are polynomial in the dimensions, the bit representation and the characteristic by value. The latter charge is permitted by \eqref{eq:dimension}.

At a stage of the calculation let $Y\Le R$ act absolutely simply on a space $X$ over a finite field $E$ by matrices $\rho$. Choose a chief series of the current $Y$ and form the nested algebras
\begin{equation}\label{eq:chief-algebras}
       1=Y_0<\cdots<Y_c=Y,\qquad
       M_{\ell}=Y_{\ell}/Y_{\ell-1},\qquad \mathscr A_{\ell}=\Span_E\rho(Y_{\ell}).
\end{equation}
Here every $Y_{\ell}$ is normal in $Y$. The local series in \eqref{eq:chief-algebras} is chosen afresh after each restriction. As in \citet[Definition~7.5]{YCL}, call this a \emph{homogeneous leaf} if the center of each $\mathscr A_{\ell}$ consists of scalars.

\begin{lemma}\label{lem:split}
From $V$ one can construct a homogeneous leaf $X$ for a subgroup $Y\Le R$ with the following properties. If $E_0$ is the endomorphism field of $V$ as an $\F_p R$-module and $\delta=\dim_E X$, there is an explicit $Y$-equivariant surjection
\begin{equation}\label{eq:leaf}
              E\otimes_{E_0}V\longrightarrow X,\qquad
                  [R:Y]\Le u,\qquad \delta[E:\F_p]\Le u.
\end{equation}
These computations take polynomial time in the input size.
\end{lemma}
\begin{proof}
The commuting algebra of the simple module $V$ is a finite division ring, hence a field $E_0$. Over it the action algebra is the full endomorphism algebra by the simple matrix algebra decomposition. Thus the initial space over $E_0$ is absolutely simple, and its dimension times $[E_0:\F_p]$ is $u$.

At any stage the restriction to $Y_{\ell}$ is semisimple. Indeed, take a simple submodule of that restriction. All its $Y$-translates are simple submodules by normality, and their sum is the whole space by simplicity for $Y$. Consequently the radical of $\mathscr A_{\ell}$ annihilates the faithful $\mathscr A_{\ell}$-module $X$ and is zero. Compute $\mathscr A_{\ell}$ by linear closure under multiplication by the generator matrices.

Suppose a center has dimension $z>1$ over the current $E$. Its primitive idempotents are permuted transitively by $Y$, since the sum over a proper nonempty orbit would project onto a proper nonzero $Y$-submodule. The center is a product of isomorphic finite extensions of $E$, of some common degree $e$ dividing $z$. Extend $E$ by degree $e$. Now this center is a product of $z$ copies of the new field. Its projections split the extended space into $z$ summands. Absolute simplicity gives transitivity again, so their dimensions are equal.

Choose one summand and take its stabilizer in $Y$. The projection onto it is equivariant for this stabilizer. The chosen summand is absolutely simple for the stabilizer. Otherwise, over an algebraic closure translate a proper nonzero invariant subspace of it to every summand. Two translating elements giving the same summand give the same subspace by stabilizer invariance. Their direct sum contradicts absolute simplicity of the space before the split.

The index at this step is $z$, the dimension falls by a factor $z$, and the field degree increases by at most $z$. The product of the successive indices is at most the starting dimension over $E_0$. The product of dimension and degree over $\F_p$ never increases. After extending the successive projections to the last field and composing we obtain \eqref{eq:leaf}. This is the splitting argument of \citet[Lemma~7.6]{YCL} restricted to one choice at a time.

Compute the stabilizer as a point stabilizer in the induced action on the $z$ projections. Retain it on the original $b$ points and evaluate its generators on the summand by constructive membership and restriction. There are at most $\log u$ splits. At each stage the actual field degree, matrix dimension and compressed generator lists have polynomial size in the original input. Changing the chief series therefore preserves the polynomial cost.
\end{proof}

\subsection{Tensor coordinates at the leaf}\label{sec:tensor}

A projective action records each invertible matrix up to a nonzero scalar. This suffices for the choice of a line. To pass back to a linear form we shall use the genuine action on $V$ and Corollary~\ref{cor:scalars}. We recall the precise tensor factors needed for the intervening projective calculation.

\begin{lemma}\label{lem:tensor}
At a homogeneous leaf the space $X$ has computable tensor coordinates. Call a layer \emph{active} when $C_{\mathscr A_{\ell}}(\mathscr A_{\ell-1})$ has dimension greater than one. They give the following tensor factors.
\begin{enumerate}
\item For an active elementary abelian layer $M_{\ell}$, there is a space $X_{\ell}$ of dimension $d_{\ell}$. Its matrix algebra has a basis of lifts of the projective image of $M_{\ell}$, and $|M_{\ell}|=d_{\ell}^2$.
\item In an active nonabelian layer each simple factor $T_\nu$ acts projectively on a space $X_\nu$ of dimension $e_\nu\Ge2$. The action is faithful and absolutely simple, with lifts spanning $\End_E(X_\nu)$.
\end{enumerate}
The action of $Y$ respects these factors up to scalars and permutations of the simple factors within a layer. The stabilizer of each factor acts through the projective normalizer of the indicated group.
\end{lemma}
\begin{proof}
Apply \citet[Lemmas~7.7 and~7.8 and Proposition~7.9]{YCL} to \eqref{eq:chief-algebras}. We detail the construction to specify the dimensions and the action that will enter the count. Each $\mathscr A_{\ell}$ is semisimple with center $E$ and hence is a split full matrix algebra over this finite field. With $\mathscr B_{\ell}=C_{\mathscr A_{\ell}}(\mathscr A_{\ell-1})$ the double centralizer decomposition gives
\begin{equation*}
               \mathscr A_{\ell}=\mathscr A_{\ell-1}\otimes_E \mathscr B_{\ell},\qquad \mathscr A_c=\End_E(X).
\end{equation*}
In fact a simple $\mathscr A_{\ell}$-module restricts to copies of the natural $\mathscr A_{\ell-1}$-module. Evaluation on the space of $\mathscr A_{\ell-1}$-homomorphisms from that natural module gives the tensor identification, with $\mathscr B_{\ell}$ acting on the multiplicity space. The group $Y$ normalizes each algebra. Conjugation on a full matrix algebra is implemented by an intertwining matrix unique up to scalar. An element of $Y_{\ell-1}$ commutes with $\mathscr B_{\ell}$, so the projective action of $Y_{\ell}$ on this space factors through $M_{\ell}$.

To see what this projective action remembers, choose one implementing matrix $b_x$ in $\mathscr B_{\ell}$ for each $x\in M_{\ell}$. If $y\in Y_{\ell}$ represents $x$, then $\rho(y)$ and $b_x$ induce the same conjugation on $\mathscr B_{\ell}$. They differ by a unit in its centralizer $\mathscr A_{\ell-1}$. Hence
\begin{equation*}
        \mathscr A_{\ell}
        =\Span_E\rho(Y_{\ell})
        \ \subseteq\ \mathscr A_{\ell-1}\otimes_E
                         \Span_E\{b_x:x\in M_{\ell}\}.
\end{equation*}
The lifts $b_x$ therefore span $\mathscr B_{\ell}$. A layer with $\mathscr B_{\ell}=E$ contributes only a one-dimensional factor, so from now on fix an active layer. The projective kernel is invariant under $Y$ because $Y$ normalizes both algebras. By minimal normality it is either trivial or the whole layer. The latter would make every $b_x$ scalar, which is impossible on an active layer.

For an elementary abelian layer, conjugating one lift by another multiplies it by a scalar. For each $x$ these scalars give a character of $M_{\ell}$, since scalar changes of the conjugating lifts cancel. If two characters were equal, the quotient of the corresponding matrices would commute with all the lifts. It would be scalar by the spanning assertion, contradicting projective faithfulness for two different elements. The lifts are thus simultaneous eigenvectors with distinct characters, hence linearly independent. Indeed conjugating a shortest dependence and subtracting a suitable scalar multiple of it would remove one term while retaining another. This gives a basis of $\mathscr B_{\ell}$ indexed by $M_{\ell}$ and proves $|M_{\ell}|=d_{\ell}^2$.

For a nonabelian layer the lifts from different simple factors commute. Their commutators are scalar, and for a fixed lift from one factor these scalars give a character on the other. Every such character is trivial by perfectness. Each $b_xb_y$ is a nonzero scalar multiple of $b_{xy}$. The spans of lifts from the individual factors are therefore commuting subalgebras which together generate $\mathscr B_{\ell}$. Each has center $E$, since its center commutes with all the subalgebras. Each has zero radical as well. Otherwise the product of its radical with the algebra generated by all the other factors would be a nonzero nilpotent ideal of $\mathscr B_{\ell}$. Commutation gives nilpotence of the product, and the identity in every other span ensures that the product contains the given nonzero ideal.

It follows that each span is a full matrix algebra over $E$. Multiplication maps their tensor product onto $\mathscr B_{\ell}$ and is injective since a tensor product of full matrix algebras over $E$ is simple. The lifts from $T_\nu$ thus act absolutely simply on the natural module $X_\nu$ of their span. Its dimension is at least two by projective faithfulness. This argument uses no assumption that the order of $Y$ is prime to the characteristic.

Finally, conjugation by $Y$ permutes the individual matrix algebras as it permutes the corresponding simple groups. The tensor product of the intertwining maps, with the induced permutations, acts on all these algebras as $\rho$ does. Since together they generate the full matrix algebra on $X$, it agrees with $\rho$ up to scalar.

All these identifications are made on generators. For an individual simple factor take its preimage in $Y_{\ell}$, span the action algebra of that preimage, and take the centralizer of $\mathscr A_{\ell-1}$ inside it. This isolates its matrix algebra. A basis of the multiplicity space and the intertwining matrices are obtained by the module calculations of Lemma~\ref{lem:split} and linear equations. No element list of a large alternating group is needed.
\end{proof}

Let $I$ index the active elementary abelian layers $\ell$. Use $\nu$ for individual simple factors of active nonabelian layers. By Lemma~\ref{lem:tensor},
\begin{equation}\label{eq:tensor}
    X\simeq\bigotimes_{\ell\in I} X_{\ell}\otimes\bigotimes_\nu X_\nu,\qquad
                       \prod_{\ell\in I} d_{\ell}\prod_\nu e_\nu=\delta.
\end{equation}
Each occurrence of a simple factor counts separately. Empty products have dimension one. Write $A_j$ for the alternating group on $j$ letters. For a nonabelian simple group $T$ let $\mu(T)$ be the smallest index of a proper subgroup. We shall use two estimates, one for individual factors and one for the whole representation.

\begin{lemma}\label{lem:letters}
For a nonabelian simple section $T$ of $R\Le S_b$ we have $\mu(T)\Le b$. Write $\Delta(T)$ for its letter domain. When $T\simeq A_j$ with $j\Ge7$, we can use the natural set of $j\Le b$ letters for $T$. In all other cases we can use the elements of $T$ as letters and have
\begin{equation}\label{eq:simple-size}
                 \log|\Aut(T)|=O(\log^2\mu(T)).
\end{equation}
In each case the action of $\Aut(T)$ on the letters is faithful. The letter domains and the bijections induced by specified isomorphisms between copies can be computed in $(\mathfrak q_b N)^{O(1)}$ bit operations. These bijections respect composition.
\end{lemma}
\begin{proof}
By the argument of Lemma~\ref{lem:sections}, $T$ embeds in $S_b$. A nontrivial orbit gives the bound on $\mu(T)$. For $A_j$ the natural index $j$ is minimal since $j!/2>(j-1)!$ for $j\Ge5$. Use \citet[Lemmas~4.7 and~4.11 and Proposition~4.18]{YCL}. Outside the alternating groups of degree at least seven they give $\log|T|\Le512\log^2\mu(T)$ and $|\Aut(T)|\Le |T|^2$. This includes $A_5$ and $A_6$. Enumerate the elements by generators and evaluate the given maps on them. Test equality modulo the denominator.

For $j\Ge7$ the cited construction gives the natural letters and every automorphism is induced by a permutation of them. The inducing bijection for a specified isomorphism is unique, since a permutation centralizing $A_j$ fixes each letter by considering its stabilizer. One can try each possible image of one letter and propagate it along the paired generators, checking the resulting bijection. Uniqueness implies compatibility with composition. On the element sets compatibility follows from evaluation. These are the simple group estimates in which we use consequences of the classification of finite simple groups.
\end{proof}

\begin{lemma}\label{lem:source}
For the factors in \eqref{eq:tensor} obtained from the conjugation section $V=A/B$ on $b$ points,
\begin{equation}\label{eq:source}
                            \Sigma=\sum_\nu\log\mu(T_\nu)=O(\log(b+2)).
\end{equation}
\end{lemma}
\begin{proof}
We check the permutation source condition of \citet[Definition~7.14]{YCL}. The starting module is the conjugation action on one elementary abelian normal section. We may restrict to subgroups, pass to images and subquotients, take sums of copies and change scalars. After passing to an image we lift each further subgroup to its full inverse image on the original points.

Both terms of the initial section $R_i/R_{i-1}$ are normal in $R\Le S_b$. Passage to the endomorphism field in Lemma~\ref{lem:split} preserves the source via the equivariant surjection
\begin{equation*}
              E_0\otimes_{\F_p}V\longrightarrow V,\qquad
                              c\otimes x\longmapsto cx,
\end{equation*}
with the new scalar structure on the right. Each subsequent projection follows a scalar extension and is equivariant for the selected stabilizer. Hence $X$ still has a source on $b$ points. Apply the first estimate of \citet[Proposition~7.18]{YCL} once to $X$. An active nonabelian layer $T^r$ contributes $r\log\mu(T)$ to \eqref{eq:source}. The estimate allows $p$ to divide $|R|$.
\end{proof}

\subsection{A line with few images}\label{sec:line}

The dimension product in \eqref{eq:tensor} controls the elementary abelian factors. For the other factors we use \eqref{eq:source} when a group is small enough to count its automorphisms. In a large alternating group we shall count only the images of a few letters.

\begin{proposition}\label{prop:line}
In $(\mathfrak q_b N)^{O(1)}$ bit operations one can construct an $E$-line in $X^*$ with at most $\mathfrak q_b^{O(1)}$ images under $Y$.
\end{proposition}
\begin{proof}
If $\delta=1$ take the entire dual. Otherwise first bound the cost in index of fixing the names of all the nonabelian simple factors in \eqref{eq:tensor}. There are at most $\lfloor\log\delta\rfloor$ such names, so the index is at most $\lfloor\log\delta\rfloor!$. The subgroup fixing the names acts projectively on each tensor factor. Choose a dual line in each. A tensor product of nonzero forms on these lines spans a line fixed by the intersection of their projective stabilizers. We bound its orbit by multiplying the individual orbit bounds and the index just obtained.

For an active elementary abelian $M_{\ell}$ choose any dual line. The projective normalizer of its image has order at most
\begin{equation*}
                          |\Aut(M_{\ell})|\,|M_{\ell}|.
\end{equation*}
Indeed, an element in the kernel of conjugation on the projective image scales each basis matrix $b_x$ indexed by $x\in M_{\ell}$ by some $c_x\in E^\times$. Since $b_x b_y$ is a nonzero multiple of $b_{xy}$, we have $c_x c_y=c_{xy}$. There are at most $|M_{\ell}|$ such characters. An element giving the trivial character centralizes the full matrix algebra and so is trivial projectively. Now $|M_{\ell}|=d_{\ell}^2$, and images of at most $\log|M_{\ell}|$ generators determine an automorphism. The logarithm of the orbit size is $O(\log^2 d_{\ell})$.

For a nonabelian simple factor $T_\nu$ the projective normalizer injects into $\Aut(T_\nu)$. As above, each projective centralizer element defines a character on $T_\nu$, trivial by perfectness. The lifts span the full matrix algebra, so the element is scalar. Except for $T_\nu\simeq A_j$ with $j\Ge7$, we can therefore choose any line and bound the logarithm of its orbit size by $O(\log^2\mu(T_\nu))$ using \eqref{eq:simple-size}.

In the remaining case identify $T_\nu$ with $A_j$ on its letters by Lemma~\ref{lem:letters}. By \citet[Proposition~7.11]{YCL}, for its absolutely simple projective representation on $X_\nu$ we can construct a line in the dual fixed by the alternating group on the complement of a set of $s_\nu\Le32\log e_\nu$ letters. This is over the current field. The matrices for generators on the letters can be evaluated in the projective representation using lifts and the tensor coordinates of Lemma~\ref{lem:tensor}. To implement this choice, try successive sizes of the distinguished set, using one set of each size by transitivity. The cited proposition allows the complement to be empty or to have at least five letters. In the first case any line works. Otherwise for each three-cycle $s$ on the complement choose a permutation $w$ which exchanges two letters of the cycle and two further letters in the complement. Then $s^{-1}w^{-1}sw=s$. The commutator of lifts on the dual is independent of their scalars and fixes every vector on a line invariant under the complementary alternating group. Conversely a nonzero vector fixed by all these commutators spans such a line, since three-cycles generate the group. This uses linear equations over $E$ and at most $j+1$ sizes. Among the successful sizes choose one minimizing $2^s\binom{j}{s}$. The cited proposition bounds this minimum by $e_\nu^{32}$, giving the required bound on $s_\nu$.

The orbit under $A_j$ has size at most $j^{s_\nu}$, since the pointwise stabilizer of those letters fixes the line. The full projective normalizer contains this inner action and embeds in $S_j$. The orbit under it has size at most $2j^{s_\nu}$. This upper bound applies also to the subgroup acting on the factor after we have fixed all factor names.

Taking logarithms, the combined bound is at most an absolute constant times
\begin{equation*}
        (\log\delta)^2+
        \Sigma^2+
                         \log(b+2)\log\delta.
\end{equation*}
Here we used $\sum_{\ell}\log d_{\ell}+\sum_\nu\log e_\nu=\log\delta$ and $j\Le b$. By \eqref{eq:dimension}, \eqref{eq:leaf} and \eqref{eq:source} this is $O(\log^2(b+2))$. The construction requires only the one chosen summand at each split, its explicit tensor coordinates, and the stated line constructions. The subgroup fixing the factor names was used only to count possible images.
\end{proof}

\subsection{Returning to the prime field}\label{sec:forms}

\begin{proposition}\label{prop:orbit}
For the elementary abelian chief factor in \eqref{eq:layer} one can find and list a single orbit $\cL$ in $V^*\setminus\{0\}$ with
\begin{equation}\label{eq:orbit}
               |\cL|\Le\mathfrak q_b^{O(1)},\qquad
                         \Span_{\F_p}\cL=V^*,
\end{equation}
in $(\mathfrak q_b N)^{O(1)}$ bit operations.
\end{proposition}
\begin{proof}
Take a nonzero form on the line of Proposition~\ref{prop:line}. Pull it back along the surjection in \eqref{eq:leaf} and restrict to $1\otimes V$. The result is a map $f:V\to E$ linear over $\F_p$. It is nonzero because the image of $1\otimes V$ spans $X$ over $E$. Both operations commute with $Y$ and preserve scalar multiples. Thus the line $Ef$ in $\Hom_{\F_p}(V,E)$ has at most $\mathfrak q_b^{O(1)}$ images under $Y$. For a set $D$ of right coset representatives of $Y$ in $R$ we have $(Ef)^R=\bigcup_{g\in D}((Ef)^Y)^g$. Thus Corollary~\ref{cor:scalars} gives a nonzero prime-field form whose orbit $\cL$ satisfies
\begin{equation*}
        |\cL|\Le b^2[R:Y]\,|(Ef)^Y|
             \Le b^2u\,\mathfrak q_b^{O(1)}
             =\mathfrak q_b^{O(1)}.
\end{equation*}
Here $u\Le\log(b!)$. The factor $b^2$ bounds the order of the cyclic scalar image of the line stabilizer. We need only a prime-field coordinate nonzero on one value of $f$ to start the traversal.

Traverse the orbit of this form under the dual generator matrices and keep each new column once. The invariant span is the whole dual by simplicity of $V$. Each traversal step uses only prime-field linear algebra on the original section. This proves the time bound.
\end{proof}

\begin{corollary}\label{cor:abelian}
For elementary abelian $M$ one can construct a mark as in \eqref{eq:mark} in time $(\mathfrak q_b N)^{O(1)}$.
\end{corollary}
\begin{proof}
Use the orbit of Proposition~\ref{prop:orbit} in \eqref{eq:equations}. The domain has $p|\cL|$ points, which is at most $\mathfrak q_b^{O(1)}$. Compute the action on it from \eqref{eq:affine}. By Lemma~\ref{lem:equations} the marked set $Z$ has stabilizer $P_0$ in $K$. Pulling back as in Lemma~\ref{lem:supplement} gives $J=\Theta R_{i-1}<R$.
\end{proof}

The chief factor determines the prime here. Once the equations are listed, their comparison in Proposition~\ref{prop:step} uses only permutations of a finite set. Lemma~\ref{lem:common-prime} can therefore choose the characteristic for the incidence moments independently of this prime.
\space
\Needspace{11\baselineskip}
\section{Simple factors and the end of the descent}\label{sec:simple}

Return to the groups in \eqref{eq:layer}. Suppose now that the minimal normal subgroup is a product of nonabelian simple groups,
\begin{equation}\label{eq:product}
                        M=\prod_{i\in I}T_i,\qquad I=\{1,\ldots,r\}.
\end{equation}
The intersection $L_0=M\cap P_0$ can be proper for two reasons. A projection may miss elements of its factor. Even when every projection is onto, one coordinate may determine another. We look for an orbit of $P_0$ on pairs of letters or on orderings of a single block. If neither search gives a mark, we will know that $L_0$ is trivial.

\subsection{Actions on letters}\label{sec:letters}

For each factor $T_i$ in \eqref{eq:product} choose the domain $\Omega_i=\Delta(T_i)$ of Lemma~\ref{lem:letters}. Conjugation by $K$ permutes the factors by isomorphisms. Use the induced letter bijections on the disjoint union
\begin{equation*}
                            \Omega=\coprod_{i\in I}\Omega_i.
\end{equation*}
Compatibility with composition makes this a $K$-action. Each $T_i$ acts faithfully on its own domain and fixes the others pointwise. On an element domain this uses the trivial center of a nonabelian simple group. For a natural alternating domain we get the usual permutations.

\begin{lemma}\label{lem:projection}
Write $L_i$ for the projection of $L_0$ to $T_i$. The group $P_0$ acts transitively on the factors of $M$. Either all $L_i$ are trivial, all are full, or all are proper and nontrivial. The actions on letters are computable in $(\mathfrak q_b N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
The factors are precisely the minimal normal subgroups of $M$ itself. Indeed a normal subgroup with nontrivial projection to $T_i$ has a nontrivial commutator with $T_i$ since $T_i$ is centerless. This commutator lies in the intersection with $T_i$, so that intersection equals $T_i$ by simplicity. It follows that conjugation by $K$ permutes the factors. The product over a proper nonempty orbit would contradict minimal normality of $M$ in $K$. Since $M$ fixes all factor names, $K=P_0M$ gives transitivity already for $P_0$. The group $P_0$ normalizes $L_0$ and therefore carries its projections to one another.

Use Section~\ref{sec:permutation} on $M$ as a section in its own right. Its solvable radical is trivial, so the simple direct factors are available by generators. Conjugate their generators and identify the factors by membership. These same images specify the isomorphisms for Lemma~\ref{lem:letters}. There are at most $\log(b!)$ factors and each domain has size $\mathfrak q_b^{O(1)}$, giving the cost bound.
\end{proof}

Every $P_0$-orbit of tuples is fixed as a set by $P_0$. We want one that some element of $M$ moves. Start with all ordered pairs of letters, allowing the two letters to coincide. If none of their orbits works, we learn something precise. For every $m\in M$ and every pair $(x,y)$ there exists $p\in P_0$ with
\begin{equation}\label{eq:pair-images}
                         (x^m,y^m)=(x^p,y^p).
\end{equation}
The element $p$ may depend on the pair. We examine this freedom using Lemma~\ref{lem:projection}.

\subsection{Trivial projections}\label{sec:trivial}

If all projections are trivial then $L_0=1$ and the map $P_0\to K/M$ is an isomorphism. Compare two actions on the same letters. On the first copy of $\Omega$ let $K$ act as above and on the second through
\begin{equation*}
                            K\longrightarrow K/M\simeq P_0,
\end{equation*}
followed by the action of $P_0$ on $\Omega$. Specify this second action on generators of $P_0$ and $M$, using the identity on $M$. Evaluate it on the given generators of $K$ by constructive membership.

Mark all ordered pairs consisting of a letter in the first copy and the same letter in the second. Every element of $P_0$ acts alike on the copies and preserves this set of pairs. Every nonidentity element of $M$ moves some letter on the first copy and fixes the second pointwise. Hence it moves the mark. In fact the stabilizer in $K$ is exactly $P_0$.

\subsection{Surjective projections}\label{sec:links}

With full projections we compare actions of different factors. For example, the diagonal subgroup of $T\times T$ projects onto each copy of $T$. Its elements preserve the graph identifying corresponding letters in the two domains. An element of a single factor can move that graph.

\begin{lemma}\label{lem:diagonal}
If $L_i=T_i$ for every $i$, some $P_0$-orbit on $\Omega^2$ is moved by $M$.
\end{lemma}
\begin{proof}
Let $\pi_i:L_0\to T_i$ be the projection and put $N_i=\ker\pi_i$. Call distinct indices $i,j$ \emph{linked} if $N_i=N_j$. Then both projections identify the same quotient, so their joint image is the graph of the isomorphism $\phi_{ij}:T_i\to T_j$ given by $\phi_{ij}(\pi_i(x))=\pi_j(x)$. Otherwise $\pi_i(N_j)=T_i$, since $N_i,N_j$ are distinct maximal normal subgroups and $T_i$ is simple.

Suppose no link occurs. Fix $i$ and intersect the $N_j$ for $j\ne i$, starting with $L_0$. At each step the current intersection $U$ and $N_j$ are normal in $L_0$ and both project onto $T_i$. Hence
\begin{equation*}
          \pi_i(U\cap N_j)\supseteq\pi_i([U,N_j])=[T_i,T_i]=T_i.
\end{equation*}
The final intersection is supported only at $i$, so $L_0$ contains the entire factor $T_i$. This holds for every $i$, contradicting $L_0<M$.

Fix one link $i,j$. By Lemma~\ref{lem:letters}, $\phi_{ij}$ induces a bijection $\bar\phi_{ij}:\Omega_i\to\Omega_j$. Choose $x\in\Omega_i$ so that $y=x^{\bar\phi_{ij}}$ is moved by some $m\in T_j$. This is possible by faithfulness. If \eqref{eq:pair-images} holds for this pair, then $p$ preserves both blocks and fixes $x$. Since $p$ normalizes $L_0$, it preserves the graph of $\phi_{ij}$ on the two factors. Compatibility with composition gives
\begin{equation*}
                       y^p=(x^p)^{\bar\phi_{ij}}=y,
\end{equation*}
contrary to $y^m\ne y$. Thus the orbit of this one pair suffices. We never have to locate the link in order to find such an orbit.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Proper nontrivial projections}\label{sec:proper}

On the element domain of a factor, a single letter can stand for an element of a proper projection. In the natural action of $A_a$ we have only $a$ letters. Here we may have to use all of them in one tuple.

\begin{lemma}\label{lem:proper}
Suppose $1<L_i<T_i$ for every $i$ and $M$ preserves every $P_0$-orbit on $\Omega^2$. Then the domains are natural alternating domains. Under these hypotheses any ordering of the letters of one block has a $P_0$-orbit of size at most $r\mathfrak q_b^{512}$, and $M$ moves this orbit.
\end{lemma}
\begin{proof}
On an element domain take $x\in L_i$ and apply \eqref{eq:pair-images} to $(x,x)$ and any $m\in T_i$. The element $p$ preserves the block, so it normalizes $L_i$ and $x^m=x^p\in L_i$. This would make $L_i$ normal in $T_i$, a contradiction. This also treats $A_5$ and $A_6$.

We are left with $T_i\simeq A_a$ on $a\Ge7$ letters. Fix a block $i$ and let $D\Le S_a$ be the group induced on $\Omega_i$ by its stabilizer in $P_0$. It normalizes the permutation image of $L_i$, so it cannot contain $A_a$. But $T_i$ can send any pair of distinct letters in this block to any other such pair. In \eqref{eq:pair-images} the element $p$ must then preserve this block. Thus $D$ is doubly transitive, hence primitive. We claim that
\begin{equation}\label{eq:primitive}
                              \log|D|\Le512\log^2 a .
\end{equation}
Apply the primitive group bound of \citet[Lemma~4.10]{YCL}, based on \citet[Theorem~1.1]{Maroti02}. Outside the order bound the action is on $\ell$-tuples of $k$-subsets of a set of size $v$, with $1\Le k\Le v/2$, and the group is between $A_v^\ell$ and $S_v\wr S_\ell$ in the product action. The four exceptional Mathieu actions already satisfy the order bound, even using $24!$. If $\ell\Ge2$, the number of coordinates in which two tuples differ is preserved and takes at least two positive values. If $\ell=1$ and $k\Ge2$, two distinct $k$-subsets can have different intersection sizes, again distinguishing ordered pairs. The remaining case $\ell=k=1$ contains $A_a$. This proves \eqref{eq:primitive}.

An ordering of the letters in $\Omega_i$ has exactly $|D|$ images within this block. By transitivity on the blocks it has equally many in each of the $r$ blocks. The total is at most $r\mathfrak q_b^{512}$ by \eqref{eq:primitive} and $a\Le b$. Now take an even permutation outside $D$. It sends the ordering outside its orbit under $P_0$, since matching the entire ordering would force agreement on every letter of the block.
\end{proof}

\begin{corollary}\label{cor:nonabelian}
For nonabelian $M$ one can construct a mark as in \eqref{eq:mark} in time $(\mathfrak q_b N)^{O(1)}$.
\end{corollary}
\begin{proof}
Enumerate the $P_0$-orbits on $\Omega^2$. Test each orbit for invariance under the generators of $M$. A failed test gives the desired mark by Lemma~\ref{lem:supplement}. If all tests pass and the domains are natural alternating domains, choose one ordering of one block. Follow its orbit by generators of $P_0$, stopping if the number of distinct tuples exceeds $r\mathfrak q_b^{512}$. Discard an incomplete orbit without testing it.

If neither search gives a mark, Lemma~\ref{lem:diagonal} excludes full projections. Lemma~\ref{lem:proper} excludes proper nontrivial projections, even when the search on orderings exceeded its limit. By Lemma~\ref{lem:projection} the projections must all be trivial. The two copies of Section~\ref{sec:trivial} now give the mark.

The pair orbits together contain $|\Omega|^2$ pairs. Each ordering has length at most $b$, and at most one tuple beyond the limit is visited. The mark on two copies has $|\Omega|$ pairs. These bounds give the stated cost. Lemma~\ref{lem:records} compares the resulting sets without forming any tuple orbit under $K$.
\end{proof}

\Needspace{15\baselineskip}
\subsection{The cost of a list of labeling cosets}\label{sec:descent}

We return to the two sets of points. The names of occupied cosets may involve equations over a prime field at one stage and tuples of letters of a simple group at another. Only the original rows and the permutations on the given points link successive stages.

\begin{proposition}\label{prop:descent}
For two explicitly given colored multisets of labeling cosets on $b$ points, the deterministic bit complexity of complete transport is
\begin{equation}\label{eq:descent}
                       2^{O(\log^2(b+2))}N^{O(1)}.
\end{equation}
The groups of the rows can differ and multiplicities can be given in binary. The two automorphism groups can be obtained within the same bound even if there is no match.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:batches}, which covers empty lists and $b\Le1$. In a nonempty batch of equal size start with $R=S_b$ and all bijections. Given the exact answer for the $R$-parents with $\Theta<R$, form \eqref{eq:layer} and use Corollary~\ref{cor:abelian} or~\ref{cor:nonabelian}. Proposition~\ref{prop:step} gives $J$ and the exact answer for the $J$-parents. An empty answer rules out any match. Otherwise replace $R$ by $J$. Since $\Theta\Le J<R$, at most $\lfloor\log(b!)\rfloor$ steps bring us to $\Theta$ and the original batch.

Let $m_0$ count the input rows before batching. Adding binary multiplicities increases their bit length by at most $\lceil\log(m_0+1)\rceil$. Retain only the new overgroup and the answer, both compressed on $b$ points. Rebuild the parents from the original rows of the batch. There are at most $m_0$ records and at most $m_0$ copies of the mark domain, one per occupied parent.

Each copy and its action have length $(\mathfrak q_b N)^{O(1)}$ in the original $N$. A subgroup of $S_b$ acts on the copies, so the parameter stays $\max(5,b)$ regardless of their number or the tuple lengths. By the accounting after Lemma~\ref{lem:records}, one absolute exponent $C$ suffices for every step and every batch intersection. With at most $m_0$ batches the total cost is bounded by
\begin{equation*}
        (m_0+1)(1+\log(b!))(\mathfrak q_b N)^C
        =2^{O(\log^2(b+2))}N^{O(1)}.
\end{equation*}
Intersect the answers in $S_b$ as in Lemma~\ref{lem:batches}. Two self-comparisons give both automorphism groups even if no match exists.
\end{proof}

In Figure~\ref{fig:parents} we can follow the answer through the two refinements by hand. At first all $4!$ bijections are possible. The parent of multiplicity two must then map to the parent of multiplicity two, and likewise for the parent of multiplicity one. The intersection forces $v\mapsto w'$. The two differences force $u\mapsto v'$ and $w\mapsto u'$, leaving $z\mapsto z'$. At this stage just the displayed map remains.

The last refinement tests the image of label three within each parent. It succeeds in the figure. If the single circle over $\{u',w'\}$ were changed from $z'$ to $v'$, the parents and their multiplicities would stay the same, yet the last comparison would reject. The proof requires no advance knowledge of which refinement will decide a comparison. Any proper decrease suffices, because the next step starts from the original list.
\space
\Needspace{11\baselineskip}
\section{The cost of excluding a subdivision}\label{sec:exclusion}

Two integers remain to be chosen. The bound $b$ limits child boundary sizes, and $t$ determines which color classes can be split. If we knew an excluded order $h$ and the constant in Proposition~\ref{prop:structure}, we could take $b=h-1$ and $t$ a sufficiently large multiple of $h^5$. We can choose both integers directly from the graphs by checking the proposed cuts before computing the groups of possible maps.

\subsection{Finding a common choice}\label{sec:search}

\begin{lemma}\label{lem:search}
Try the construction of Definition~\ref{def:rule} on both graphs in the order
\begin{equation}\label{eq:search}
                          b=2,4,8,\ldots,\qquad t=b^5.
\end{equation}
Stop as soon as both constructions succeed. The search takes polynomial time in $n+2$. For every common excluded order $h\Ge3$ the selected parameters satisfy $b=O(h)$ and $t=O(h^5)$.
\end{lemma}
\begin{proof}
The diagonal classes partition the interior of each piece. Thus testing \eqref{eq:anchor} on all classes takes at most $|V(W)|$ single-seed closures. One ordinary closure and the boundary checks finish the work at that piece. By Lemma~\ref{lem:pool} at most $n$ pieces are visited per graph, even in a failed attempt.

Once $t\Ge n$, every nonsingleton class can be split. Every pair-colored closure is then full, so the first diagonal class qualifies at each root. The ordinary closure is full as well. There are no children. An empty graph has no roots and imposes no test. Thus there are $O(\log(n+2))$ attempts, each of polynomial cost. After a failure we have $b^5<n$ and the next threshold is $32b^5$, so the chosen $t$ is at most $32(n+1)$.

For the bound in terms of $h$, choose an absolute $C_0\Ge1$ with $C_0^5\Ge\max\{3,c_*\}$. The first power of two $b$ at least $C_0h$ is less than $2C_0h$. By Lemma~\ref{lem:cores} both constructions succeed at this choice. An earlier success only decreases the bounds. The algorithm has no need of $C_0$.
\end{proof}

The argument uses no monotonicity. A failed check discards the trees and leaves the isomorphism question open.

\subsection{Putting the bounds together}\label{sec:main-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Run the search \eqref{eq:search} from the two graph presentations. At the first common success keep the pieces and their selected classes. Construct the trials of Proposition~\ref{prop:trials} only for these trees. By Lemma~\ref{lem:cores} every genuine isomorphism of marked pieces preserves the decomposition, and the trials cover its restrictions. Both statements hold even at an early success.

Process the pieces in the order of Lemma~\ref{lem:pool}. Both inputs together give at most $2n$ pieces and hence at most $4n^2$ ordered pairs, including the comparisons within each input. Index each list by its parent piece and an occurring boundary there. There are at most $2n$ lists, since each contains a row from at least one child and each child contributes to just one list.

The same list comparison serves every trial, so at most $4n^2$ ordered list comparisons suffice. For a fixed trial the entries in \eqref{eq:boundary-table} use distinct pairs of lists, since the representative $f$ maps the boundary names bijectively. Each pair of lists comes from a unique pair of parents, with at most $n$ trials by Proposition~\ref{prop:trials}. Hence all boundary tables together have at most $4n^3$ entries.

For a child boundary of size at most $b$, Proposition~\ref{prop:descent} computes the whole set \eqref{eq:admissible} in the form required by Proposition~\ref{prop:assembly}. We may therefore use $F(b)=\mathfrak q_b^{O(1)}$ in \eqref{eq:assembly}. Together with the polynomial time of the search, this gives a bit bound of
\begin{equation}\label{eq:combined}
                  \bigl(\mathfrak q_b^{O(1)}+\mathfrak q_t^{O(1)}\bigr)
                                    (n+2)^{O(1)}.
\end{equation}
The first term measures the cost of the lists at actual boundaries. The second covers the trials, the comparisons of the induced cores and the simultaneous use of the lists in \eqref{eq:boundary-table}. The number of components meeting any one boundary enters only the polynomial factor. In particular no sum of exponents over depths is needed.

By Lemma~\ref{lem:search}, both $\log(b+2)$ and $\log(t+2)$ are $O(\log(h+2))$. Substitution into \eqref{eq:size} and \eqref{eq:combined} proves \eqref{eq:main}. All counts used absolute polynomial exponents, including the costs of arithmetic over finite fields, lifts to the given permutation domains and reconstruction of the automorphism groups. For $h\Ge3$ we have $\lceil\log(h+2)\rceil=O(\log h)$, and for $n\Ge2$ we can absorb the fixed constants into a power of $n$. This gives the stated equivalent form.

The two groups from Proposition~\ref{prop:assembly} are given on the original vertices, each by at most $(n+1)^2$ generators. If there is a witness, \eqref{eq:iso} describes the complete answer. The rule for selecting the cores ignores optional input colors, so every color-preserving map is still covered. Lemma~\ref{lem:align} tests the actual colors in each core and Lemma~\ref{lem:extend} preserves them on passing from the children to the whole piece. This proves the assertion also with the indicated color data.
\end{proof}

\subsection{A shorter route to fixed-parameter tractability}\label{sec:shorter}

The largest orbit on the labels has size $k_0\Le b$, regardless of the length of the list. The orbit bound in Proposition~\ref{prop:baseline} therefore suffices for a fixed polynomial exponent on $n$.

\begin{corollary}\label{cor:shorter}
One can obtain the full output of Theorem~\ref{thm:main} in $2^{O(h)}(n+2)^{O(1)}$ bit operations using the preliminary list comparison alone.
\end{corollary}
\begin{proof}
Keep the search and the trials. In \eqref{eq:assembly} use the bound \eqref{eq:baseline} of Proposition~\ref{prop:baseline} in place of the descent, giving $F(b)=2^{O(b+1)}$. The remaining term is $\mathfrak q_t^{O(1)}=2^{O(\log^2(h+2))}$. Since $b=O(h)$, both costs fit the stated bound.
\end{proof}

\Needspace{10\baselineskip}
This proof omits the construction of marks for the descent. Both arguments still need the subset comparison of Proposition~\ref{prop:subsets}, proved in Appendix~\ref{sec:subset-proof}. It matches the classes in Proposition~\ref{prop:closure} and the boundaries in Lemma~\ref{lem:align}. The preliminary estimate gives polynomial time for $h=O(\log(n+2))$. The full descent gives the larger range \eqref{eq:range} with the same trials and order of piece comparisons.

Take $n=2^{j^2}$ and $h=2^j$ as in Section~\ref{sec:families}. Both proofs spend $2^{O(j^2)}$ on the cores, including the polynomial in $n$. For the lists the orbit estimate alone allows a factor of $2^{O(2^j)}$. Even using $m\Le n$ in \eqref{eq:baseline} gives $2^{O(j^4)}$, which does not guarantee polynomial time. Refining occupied cosets gives $2^{O(j^2)}$ for the lists as well.
\space
\Needspace{24\baselineskip}
\section{Conclusion}\label{sec:conclusion}

The two vertices of degree five in Figure~\ref{fig:ends} have only two candidate correspondences. Adding a thousand more paths between them leaves those same two choices. What changes is the evidence for each choice. In that example two integer counts suffice. In a general piece each new component contributes a set of maps from labels to the boundary, and we must preserve their multiplicities under a single map of the core.

The distinction between the size of a boundary and the length of this list accounts for the parameter dependence in Theorem~\ref{thm:main}. The boundary theorem gives fewer than $h$ points at an attachment for the guaranteed choice of parameters. It places no comparable bound on the number of components there. Refining only the occupied cosets lets us use the number of points for the group calculations while charging polynomially for the written list. The actual computation can take advantage of smaller boundaries without knowing an excluded order. Appendix~\ref{sec:parameters} gives a bound in terms of choices that succeed on the input.

The distinction also matters at the output. If a hundred children on the same boundary have equal rows and the same marked type, all their permutations can be realized while fixing the core pointwise. The ninety-nine exchanges with one fixed child generate all these permutations. Discarding multiplicities would hide this part of the automorphism group.

Can a canonical labeling be obtained within the same time bound? For an isomorphism test we could choose one reference child among the children of \emph{both} graphs. The choice determined common label coordinates, and the test for extending a particular map was independent of that choice. To label one graph in isolation we would need to compare the outcomes of such choices without the second graph. The canonical labeling of a batch in Section~\ref{sec:preliminary} solves a local instance of this problem. Our refinement of labeling cosets preserves the family of matches between two given lists. It leaves open how to choose a common labeled form for every copy of a list at the smaller cost, and how to make those choices compatible on intersecting boundaries.
\space

\subsection*{Formal verification}\label{note:verification}
\addcontentsline{toc}{subsection}{Formal verification}
The \href{https://xuda-ye-math.github.io/Graph-Isomorphism-Exclude/verification.html}{Lean~4 formalization} verifies Theorem~\ref{thm:main} for uncolored graphs. Given only the orders and adjacency lists, one deterministic bit RAM program satisfies \eqref{eq:main} with $C=1$. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/blob/main/Lean/GIE/Model/Literal.lean\#L17-L37}{cost} covers input, execution and output. Even for unequal orders, the program returns both generating sets. In Corollary~\ref{cor:hypergraphs}, the bound \eqref{eq:hypergraphs} counts the decoding of every incidence row, including repetitions.

Lean also verifies the \href{https://xuda-ye-math.github.io/Graph-Isomorphism-Exclude/verification.html\#closures}{closure and tuple bounds} of Proposition~\ref{prop:closure} and Corollary~\ref{cor:roots}. The Lean proof of Theorem~\ref{thm:main} allows repeated expansion of a small core and recovers generators by fixing vertex images. In Proposition~\ref{prop:adaptive} the \href{https://xuda-ye-math.github.io/Graph-Isomorphism-Exclude/verification.html\#parameters}{parameter test} expands each core once and reports failure separately from nonisomorphism. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/blob/main/Lean/GIE/Integration/Race.lean\#L48-L62}{program} for Corollary~\ref{cor:race} receives only the graphs. By raising its budget in stages it meets the bound for every successful triple in a single run.

The \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/blob/main/Lean/GIE/Integration/Main.lean\#L32-L43}{graph proof} states the classification of finite simple groups as \texttt{GI.CFSG}. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/blob/main/Lean/External/Graph-Isomorphism/Equivalence/Classification.lean\#L19-L24}{library} of \citet{YCL} derives it from \href{https://github.com/AxiomMath/CFSG}{AxiomMath's theorem} in the notation of \href{https://github.com/TauCetiProject/TauCeti}{Tau Ceti}. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/blob/main/Lean/GIE/Integration/Classification.lean\#L18-L66}{final module} supplies this proof to each result. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/blob/main/Lean/Build.log}{log} identifies the reused libraries and supplied proofs.
\space

\subsection*{Declaration of AI use}
\addcontentsline{toc}{subsection}{Declaration of AI use}
The authors used GPT-6.3~Astra to develop the algorithm and its proof and to prepare this manuscript. The authors take full responsibility for the paper.

\Needspace{29\baselineskip}
\appendix
\section{Bounds from successful parameter choices}\label{sec:parameters}

The excluded order in Theorem~\ref{thm:main} guarantees that a particular construction will succeed. The tests themselves only refer to the graphs. Here we allow several vertices of an interior to supply a diagonal class, and count the choices needed to find their images. The order of the class and the order of a tuple play quite different roles.

\subsection{Selecting a class by the existence of a tuple}\label{sec:tuple-rule}

\begin{definition}\label{def:success}
Take $n$ to be the larger graph order. For integers
\begin{equation*}
          5\Le t\Le\max(5,n),\qquad
          1\Le b\Le t,\qquad 1\Le\kappa\Le\max(1,n),
\end{equation*}
use Definition~\ref{def:rule} with the following change. In the connected interior $W=G-S$ choose the first diagonal class $X$ in color order for which there exists an ordered tuple $\mathbf a$ of at most $\kappa$ distinct vertices of $W$ with
\begin{equation}\label{eq:tuple}
                         X\subseteq\cl_t(W,\chi_W,\{\mathbf a\}),
\end{equation}
where $\{\mathbf a\}$ is the set of entries. If no class qualifies the choice fails. Call $(t,b,\kappa)$ \emph{successful} if the resulting constructions pass every check in both graphs.
\end{definition}

The tuple need not lie in $X$. Even for $\kappa=1$ the test in \eqref{eq:tuple} differs from \eqref{eq:anchor}, which requires every vertex of $X$ to suffice by itself. The property of admitting a tuple is invariant under isomorphisms, so the selected class is carried to its counterpart. We may enumerate tuples in any order once we have fixed the class being tested. Selecting the first class reached by an arbitrary enumeration of tuples could lose invariance.

\begin{proposition}\label{prop:adaptive}
For every successful choice the bit complexity of finding both automorphism groups and the full isomorphism answer is
\begin{equation}\label{eq:adaptive}
                 2^{O(\log^2(t+2)+\kappa\log(n+2))}(n+2)^{O(1)},
\end{equation}
including the cost of checking the choice. Using only Proposition~\ref{prop:baseline} for the lists adds at most $O(\min\{b,r_m^2\})$ to the exponent, where $m$ is the largest batch size encountered.
\end{proposition}
\begin{proof}
For each class test existence by enumerating tuples and computing the corresponding closures. The number of tuples of length at most $\kappa$ is at most $(n+1)^\kappa$, by padding with a symbol outside the vertex set. Each test is polynomial. The arguments of Lemmas~\ref{lem:cores} and~\ref{lem:pool} give invariant cores and at most $n$ pieces per graph. Indeed \eqref{eq:interior-partition} still removes the nonempty class $X$ from the interior. The same count applies to the part of the trees visited in a failed attempt.

For a comparison choose one source witness $\mathbf a$ for \eqref{eq:tuple}. Try every ordered tuple of distinct target vertices of that length in the target interior $W'$. We cannot require the image to be the witness found when constructing the target tree. For each trial the seed map is prescribed. Apply Proposition~\ref{prop:closure} and discard a rejection or a target closure missing any point of $X'$. Require $X$ to map onto $X'$ before projecting, as in Proposition~\ref{prop:trials}. This retains every genuine restriction for the trial containing the actual image of $\mathbf a$. The tuple may include vertices forgotten by the projection, so the returned cosets can overlap. Only coverage is used in Proposition~\ref{prop:recover}.

Taking the product with all bijections of the old boundaries and returning to the whole piece gives at most $(n+2)^\kappa$ trials per pair. Each uses the same time per trial as before. In Proposition~\ref{prop:assembly} the order and number of piece comparisons are unchanged. Take $\alpha=\kappa\log(n+2)$ in the observation following \eqref{eq:assembly}. Since $b\Le t$, the list cost in \eqref{eq:descent} is absorbed by $\mathfrak q_t^{O(1)}$. Substituting \eqref{eq:baseline} instead gives the stated extra term.
\end{proof}

\subsection{A common choice without a supplied parameter}\label{sec:race}

\begin{corollary}\label{cor:race}
One deterministic algorithm achieves \eqref{eq:adaptive} for every successful triple without receiving the triple. If $d$ is the larger maximum degree, then $(\max(5,d),1,1)$ is successful.
\end{corollary}
\begin{proof}
Let $t\Ge d$ and suppose a vertex has become a singleton in a connected graph. At stability a class containing a neighbor consists solely of neighbors of that vertex, by the count at its singleton name. Hence the class has size at most $d$ and must itself be a singleton. This argument also applies to the pair coloring, because its arc colors include the adjacency bit. Induction along paths gives full closure from any one seed.

At a root the interior is the whole component. One seed certifies any diagonal class. The selected class is nonempty, so its ordinary closure is full and there are no children. Isolated vertices and the empty graph cause no exception.

There are polynomially many triples in Definition~\ref{def:success}. Interleave their deterministic computations in a fixed cyclic order, starting each with its structural checks. Discard a failed attempt. Return the first completed answer from a successful one, including a negative comparison with the two automorphism groups. At least the degree choice succeeds. Every completed answer is correct by Proposition~\ref{prop:adaptive}. Direct simulation costs at most a polynomial in the number of attempts and in the time of any successful computation, which preserves the form of \eqref{eq:adaptive}.
\end{proof}

For instance, suppose both inputs admit a common successful choice with
\begin{equation*}
        \log(t+2)=O\bigl(\log^{3/4}(d+2)\bigr),\qquad
        \kappa\log(n+2)=O\bigl(\log^{3/2}(d+2)+\log(n+2)\bigr).
\end{equation*}
Substitution into \eqref{eq:adaptive} gives $2^{O(\log^{3/2}(d+2))}(n+2)^{O(1)}$. The existence of the common choice is an additional hypothesis.

There is a limitation to trying to make a single small group on all vertices by prescribing a few roots. Delete a perfect matching from $K_{q,q}$ and give the two vertices of each missing edge the same column index. Simultaneous permutations of the columns preserve the graph. Suppose $q-\kappa>t\Ge5$. A tuple of at most $\kappa$ vertices meets at most $\kappa$ columns. Choose $q-\kappa$ untouched columns and permute them simultaneously on the two sides, fixing all other columns. The resulting subgroup of the pointwise stabilizer of the tuple is a copy of $S_{q-\kappa}$. Its alternating composition factor has order $(q-\kappa)!/2>(q-\kappa-1)!$, so it cannot embed in $S_t$. By Lemmas~\ref{lem:sections} and~\ref{lem:letters}, no single group in $\widehat\Gamma_t$ acting on the entire vertex set can contain all these automorphisms. The example concerns that particular way of obtaining a candidate group. It places no lower bound on the time for isomorphism testing and allows the use of smaller cores or several trials.
\space
\clearpage
\section{Transport of subset families by incidence moments}\label{sec:subset-proof}

We prove Proposition~\ref{prop:subsets}. A permutation of $I$ acts on ordered pairs of points, so we can compare the numbers of sets containing each pair. Counts on longer tuples carry more information. At the length where they determine the family, writing down the tuples may already take too long. We shall keep just one row for each listed set. Agreement of the counts at one length will give an action on the span of these rows in which we can compare counts at twice that length.

After a change of basis the matrices on the span need have no visible permutation structure. We first prove the linear result that permits this change. We use the group calculations of Sections~\ref{sec:permutation} and~\ref{sec:tables} and the module constructions of Sections~\ref{sec:one-summand} and~\ref{sec:tensor}. None of these calls requires the subset comparison or the graph algorithm.

\subsection{Nonmodular representations and minimum indices}\label{sec:minimum-indices}

\begin{definition}\label{def:nonmodular}
In \emph{nonmodular vector transport} we are given $\Gamma\Le S_v$ in $\widehat\Gamma_t$, a prime $p$ with $p\nmid |\Gamma|$, a linear action $\rho$ of $\Gamma$ on a row space over $\F_p$ and two vectors $x,y$. The matrices of the generators are given. We seek the complete answer in $\Gamma$ for $x\rho(g)=y$. The size $N$ in \eqref{eq:size} includes $p$ by value.
\end{definition}

In Section~\ref{sec:tensor} we obtained \eqref{eq:tensor} from a simple module. To bound the sum of the logarithms of the minimum indices, \eqref{eq:source} used the origin of that module in a permutation group. Here the module can be arbitrary. The freedom to choose the characteristic will allow us to bound this sum by the logarithm of the dimension alone.

\begin{lemma}\label{lem:ordinary-index}
For a nonabelian finite simple group $T$ let $D_0(T)$ be the least dimension of a nontrivial irreducible complex representation. There is an absolute constant $C$ such that
\begin{equation}\label{eq:ordinary-index}
                           \mu(T)\Le D_0(T)^C .
\end{equation}
\end{lemma}
\begin{proof}
We use the simple group families in \citet[Table~4.1]{YCL}. Every nontrivial representation of $T$ is faithful. In $A_j$, disjoint three-cycles generate an elementary abelian subgroup of rank $\lfloor j/3\rfloor$. The characters occurring on restriction must separate its elements. Thus $D_0(A_j)\Ge\lfloor j/3\rfloor$, while the natural action gives $\mu(A_j)\Le j$.

Consider a classical group of natural dimension $l\Ge16$ and field parameter $q$. Its projective point action has a nontrivial orbit and the matrix field has size at most $q^2$, giving $\mu(T)\Le q^{2l}$. Use the copy of $\operatorname{SL}_j(q)$ up to scalars in the natural model of \citet[Definition~5.5 and the proof of Lemma~5.6]{YCL}. In the linear case take $j=l$. Otherwise choose $j\Ge(l-2)/2$ hyperbolic pairs. Act by a matrix and its inverse transpose on the two halves, fixing the remaining space. For a unitary form use entries in the fixed field. In the orthogonal case perfectness puts the image in the derived group.

The subgroup of upper unitriangular matrices with free entries only in the first row survives the scalar quotient faithfully. Identify it with the rows $a\in\F_q^{j-1}$. For a fixed nontrivial additive character $\psi$ of $\F_q$, its characters are $a\mapsto\psi(az)$ for columns $z\in\F_q^{j-1}$. They are distinct since each nonzero linear form is onto. The group $\operatorname{SL}_{j-1}(q)$ on the remaining coordinates normalizes this subgroup and is transitive on the nonzero columns. At least one nontrivial character occurs on restriction, so all of them occur. Since $j-1\Ge l/4$, we have
\begin{equation*}
          D_0(T)\Ge q^{j-1}-1,\qquad
          \mu(T)\Le q^{2l}\Le \bigl(D_0(T)+1\bigr)^8.
\end{equation*}

The remaining groups of Lie type have bounded rank. For rank $r$, \citet[Proposition~2.3]{GPS20} give $|T|<D_0(T)^{8r^2}$, and $\mu(T)\Le |T|$. The sporadic groups and any exceptional small cases can be absorbed by increasing $C$, since $D_0(T)\Ge2$.
\end{proof}

\begin{lemma}\label{lem:nonmodular-weight}
Let $X$ be a homogeneous leaf obtained by splitting a simple summand in Definition~\ref{def:nonmodular}. Put $\delta=\dim_E X$. Index the nonabelian simple factors in \eqref{eq:tensor} by $\nu$, with multiplicity. Then
\begin{equation}\label{eq:nonmodular-weight}
                   \Sigma=\sum_\nu\log\mu(T_\nu)\Le 2C\log\delta .
\end{equation}
\end{lemma}
\begin{proof}
First let $p\nmid |T|$. The dimensions of the simple modules of $T$ over $\overline{\F}_p$ are the ordinary irreducible degrees, with the trivial module corresponding to the trivial character. To see this, localize the ring of integers of the cyclotomic field of $|T|$-th roots of unity at a prime above $p$. The local ring $\mathcal O$ contains all the ordinary character values and $|T|$ is a unit. For each ordinary irreducible character $\chi$ take the central idempotent
\begin{equation*}
               e_\chi=\frac{\chi(1)}{|T|}\sum_{g\in T}\chi(g^{-1})g.
\end{equation*}
These idempotents are orthogonal and sum to one. Each $\mathcal O[T]e_\chi$ is a direct summand of a finite free module over a local ring, hence free. Extending to the complex numbers gives its rank $\chi(1)^2$.

After reduction and extension to $\overline{\F}_p$ the summands therefore retain these dimensions. The algebra is semisimple by averaging, and its center has the class sums as a basis. The number of simple matrix blocks is consequently the number of ordinary irreducible characters. Each reduced summand is nonzero and must account for exactly one block. The trivial idempotent remains the averaging operator. This proves the assertion on dimensions.

Each $T_\nu$ is a section of a subgroup of $\Gamma$, so $p\nmid |T_\nu|$. Its action on $X_\nu$ in Lemma~\ref{lem:tensor} is projective. Conjugation $B\mapsto A^{-1}BA$ on $\End_E(X_\nu)$ is independent of the scalar chosen for the lift $A$, and only scalar matrices act trivially. This genuine faithful representation has a nontrivial simple constituent over $\overline{\F}_p$. Hence $D_0(T_\nu)\Le e_\nu^2$. Applying \eqref{eq:ordinary-index} to the factors in the dimension product \eqref{eq:tensor} gives
\begin{equation*}
                \sum_\nu\log\mu(T_\nu)\Le 2C\sum_\nu\log e_\nu
                                      \Le 2C\log\delta.
\end{equation*}
The change of characteristic enters only in the estimate.
\end{proof}

\subsection{Nonmodular vector transport}\label{sec:nonmodular-vectors}

A vector in a tensor product can have many expressions as a sum of pure tensors. Choosing an expression and matching its terms could lose a map. Instead we use linear projections that separate vectors in a fourth tensor power. This power allows the elementary abelian layers to be treated on permuted lines. The fourth power that will occur in the incidence calculation has a different origin, the doubling of the order of a moment.

The ordinary transport theorem of \citet[Definition~7.19 and Theorem~24.11]{YCL} requires a permutation source. A permutation presentation of the acting group alone gives no such source for the compressed row space. We use their coordinate construction with $d=t$ and leaf dimension $m=\delta$, and bound its cost by \eqref{eq:nonmodular-weight}.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:projected-lines}
Let $Y\Le \Gamma$ be the group of a leaf $X$ as in Lemma~\ref{lem:nonmodular-weight}. Write $\rho$ for its action on $X$, also after extension of scalars, and retain $N$ for the original input size. Over an explicit finite extension $F$ of $E$ one can construct surjections
\begin{equation}\label{eq:leaf-projections}
       \pi_\alpha:(F\otimes_E X)^{\otimes4}\longrightarrow W_\alpha,\qquad
                      \bigcap_\alpha\ker\pi_\alpha=0 .
\end{equation}
The group $Y$ permutes $(\delta+2)^{O(1)}$ labels. Its maps $D_{\alpha,g}:W_\alpha\to W_{\alpha^g}$ satisfy
\begin{equation}\label{eq:leaf-transitions}
    \pi_\alpha D_{\alpha,g}=\rho(g)^{\otimes4}\pi_{\alpha^g},\qquad
    D_{\alpha,g}D_{\alpha^g,h}=D_{\alpha,gh}.
\end{equation}
The construction and the complete transport of two given lines of $W_\alpha$ under the label stabilizer $Y_\alpha$ each take $(\mathfrak q_t N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
The leaf is absolutely simple by Lemma~\ref{lem:split}. Its projective factors are those of Lemma~\ref{lem:tensor}, and every simple section of $Y$ embeds in $S_t$ by Lemma~\ref{lem:sections}. Thus we can use the refined projections of \citet[Lemma~7.20, Definition~7.21 and Lemma~23.16]{YCL}. They give \eqref{eq:leaf-projections} with polynomially many labels and polynomial total dimension in $\delta+2$. We keep every label, even when the vector being tested has zero image.

The kernels move with the labels. For any linear section $s_\alpha$ of $\pi_\alpha$ we may therefore use
\begin{equation*}
                 D_{\alpha,g}=s_\alpha\rho(g)^{\otimes4}\pi_{\alpha^g}.
\end{equation*}
Changing the section changes the lift of a vector by an element of the kernel, which is killed at the other end. This proves the first identity of \eqref{eq:leaf-transitions}, and surjectivity gives the second. In particular these transitions retain the scalars.

On lines the action of $Y_\alpha$ factors through its image $A_\alpha$ in the formal group $P_\alpha$ of local actions and permutations of like slots. We use \citet[Proposition~24.8]{YCL} before the estimate involving a permutation source. It gives a subgroup $P_\alpha^1$, a surjection $\theta:\widehat P\to P_\alpha^1$ and the groups
\begin{equation*}
       A_\alpha^1=A_\alpha\cap P_\alpha^1,\qquad
       \widetilde A_\alpha=\theta^{-1}(A_\alpha^1).
\end{equation*}
The formal group permits independent local choices. The full preimage $\widetilde A_\alpha$ keeps the relations among these choices imposed by the original action.

Put $u_\star=\max\{64,129\lceil\log(\delta+2)\rceil\}$. The cover has at most $u_\star$ positions. A position represented on an $n_i$-dimensional space over $E_i$ has weight $n_i\lceil\log |E_i|\rceil$, and an individual letter has weight one. Write $W$ for the total weight. By \citet[equations (24.9)--(24.11)]{YCL} and \eqref{eq:nonmodular-weight},
\begin{equation}\label{eq:nonmodular-cover}
       \log[A_\alpha:A_\alpha^1]+W+u_\star
       =O\bigl(\log(\delta+2)+\Sigma\bigr)=O\bigl(\log(\delta+2)\bigr).
\end{equation}
The sum $\Sigma$ still counts every original slot with multiplicity. Constructing the cover and listing the right cosets of $A_\alpha^1$ in $A_\alpha$ takes $2^{O(\log(\delta+2)+\Sigma)}(\mathfrak q_t N)^{O(1)}$ bit operations.

In this cover only a large classical factor in defining characteristic $p$ can give a position of weight at least $\lceil\log(u_\star+2)\rceil$. Such a group contains a nontrivial $p$-subgroup by the construction in Lemma~\ref{lem:ordinary-index}. As the group is a section of $\Gamma$, this is impossible. Thus every position is light in the sense of \citet[Definition~24.1]{YCL}.

In each coset $A_\alpha^1a$ move the target line back by $a^{-1}$. Apply \citet[Lemma~24.2]{YCL} with the scalar algebra on $W_\alpha$ to obtain the full line transporter in $\widetilde A_\alpha$. All lifts of one image agree on lines. Project by $\theta$, restore $a$ on the right and merge the successful pieces by Lemma~\ref{lem:merge}. Take the full inverse image in $Y_\alpha$, retaining even elements that act by scalars. By \eqref{eq:nonmodular-cover} and $\delta\Le N$, the total cost over the cosets is
\begin{equation*}
       [A_\alpha:A_\alpha^1]\,2^{O(W+u_\star)}(\mathfrak q_t N)^{O(1)}
                     =(\mathfrak q_t N)^{O(1)}.
\end{equation*}
\end{proof}

\begin{lemma}\label{lem:nonmodular-leaf}
The complete transport of two vectors at such a leaf takes $(\mathfrak q_t N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
We shall use the scalar comparison of \citet[Lemmas~5.18 and~5.19]{YCL} twice. Suppose every element of a coset $Lf$ carries the line of $w$ to the line of $w'$ in a genuine action $g\mapsto D_g$. Then
\begin{equation}\label{eq:two-scalars}
              w'D_f^{-1}=\lambda w,\qquad
              wD_l=\chi(l)w\quad(l\in L).
\end{equation}
Read the scalars at any nonzero coordinate of $w$. The second rule is a homomorphism, and the required elements of $Lf$ form $\chi^{-1}(\lambda)f$.

The cited scalar algorithm computes this whole fiber in polynomial time from the original permutation presentation. It works on any subcoset of the line transporter. This is why we kept the genuine transitions in \eqref{eq:leaf-transitions}.

Return $Y$ for two zero vectors and reject a single zero. Otherwise write
\begin{equation*}
               a_\alpha=x^{\otimes4}\pi_\alpha,\qquad
               b_\alpha=y^{\otimes4}\pi_\alpha .
\end{equation*}
Keep every label, including those with zero output. For each pair $\alpha,\beta$ choose $h\in Y$ carrying $\alpha$ to $\beta$, leaving the entry empty if there is none. For $g=lh$ with $l\in Y_\alpha$ we require
\begin{equation*}
               a_\alpha D_{\alpha,l}=b_\beta D_{\alpha,h}^{-1}.
\end{equation*}
For two zeros the entry is $Y_\alpha h$. For exactly one zero it is empty. Otherwise compare the lines by Lemma~\ref{lem:projected-lines}, apply \eqref{eq:two-scalars} with the genuine transitions in $Y_\alpha$, then restore $h$.

A successful entry is the stabilizer of a label and its vector followed by one match. A match, a reverse match and a match on successive labels carry the first vector to the last by \eqref{eq:leaf-transitions}. This proves \eqref{eq:rectangle}. Solve the table by Proposition~\ref{prop:explicit}. By \eqref{eq:leaf-projections} its solutions are exactly the $g$ satisfying
\begin{equation*}
                      \bigl(x\rho(g)\bigr)^{\otimes4}=y^{\otimes4}.
\end{equation*}
Choose an $E$-linear functional $\ell$ with $\ell(y)=1$ and extend it to $F$. Contract the last three factors to get $w\ell(w)^3=y$ for $w=x\rho(g)$. Thus every solution carries the original line to the required line. Apply \eqref{eq:two-scalars} to the entire answer in the original action. This second test removes any remaining fourth root of unity. There are $(\delta+2)^{O(1)}$ entries. Lemma~\ref{lem:projected-lines} and \eqref{eq:explicit} give the cost.
\end{proof}

\begin{proposition}\label{prop:nonmodular}
Nonmodular vector transport takes $(\mathfrak q_t N)^{O(1)}$ deterministic bit operations.
\end{proposition}
\begin{proof}
In dimension zero return $\Gamma$. Since $p\nmid |\Gamma|$, every submodule has an invariant complement. Find a simple submodule by the algorithms in Section~\ref{sec:one-summand}. Solve linear equations for an equivariant retraction onto it, which exists by averaging, and continue on the kernel. Each summand obtained this way is invariant, even in the presence of isomorphic copies. Intersect the complete comparisons on these summands inside $\Gamma$ by Proposition~\ref{prop:explicit}.

Fix one simple summand $V$ of prime-field dimension $u$ and denote its two vectors again by $x,y$. Follow just one path in Lemma~\ref{lem:split} with $\Gamma$ in place of $R$. This uses only simplicity, with the characteristic charged by value. Restrict the surjection in \eqref{eq:leaf} to $1\otimes V$ to obtain a $Y$-equivariant map $\pi:V\to X$ over $\F_p$. It need not be onto. It is nonzero, since $1\otimes V$ spans the domain over $E$.

How much of a vector can we see through this one map? Enumerate the right cosets $Yr_i$ of $Y$ in $\Gamma$, with $1\Le i\Le k=[\Gamma:Y]\Le u$. Write $wg$ for the action of $g$ on a vector $w$, and put $\Phi_i(w)=\pi(wr_i^{-1})$. If $i^g=j$ then $r_i g r_j^{-1}\in Y$, so
\begin{equation}\label{eq:translates}
       \Phi_j(wg)=\pi\bigl((wr_i^{-1})(r_i g r_j^{-1})\bigr)
                  =\Phi_i(w)(r_i g r_j^{-1}).
\end{equation}
Thus the common kernel of the $\Phi_i$ is $\Gamma$-invariant. It is proper because $\pi\ne0$ and hence is zero by simplicity. The translates therefore determine the vector.

We can now use a single table on the cosets. For each pair of indices form
\begin{equation}\label{eq:induced-table}
              T_{ij}=r_i^{-1}\{a\in Y:\Phi_i(x)a=\Phi_j(y)\}r_j .
\end{equation}
Lemma~\ref{lem:nonmodular-leaf} computes the middle set. A nonempty entry is a right coset in $\Gamma$ whose elements carry $i$ to $j$. In the product $T_{ij}T_{i'j}^{-1}T_{i'j'}$ the inner representatives cancel. The three maps on the leaf carry $\Phi_i(x)$ through $\Phi_j(y)$ and $\Phi_{i'}(x)$ to $\Phi_{j'}(y)$, proving \eqref{eq:rectangle}.

Apply Proposition~\ref{prop:explicit} to \eqref{eq:induced-table} in $\Gamma$ itself. An element fixing all coset names can still act on the vectors. By \eqref{eq:translates} a solution is exactly an element satisfying $\Phi_j(xg)=\Phi_j(y)$ for all $j$. The zero common kernel makes this equivalent to $xg=y$.

There are at most $u^2$ calls on the chosen leaf. By \eqref{eq:leaf} we have $\delta[E:\F_p]\Le u$. The subgroup $Y$ still has order prime to $p$ and belongs to $\widehat\Gamma_t$ by Lemma~\ref{lem:sections}. Retain its generators and every table answer on the original $v$ points. The path data and the table have polynomial size in $N$. Over all summands the number of calls is at most the square of the input dimension.
\end{proof}

\subsection{Incidence moments and compression}\label{sec:incidence-moments}

Return to a group $J\Le\Sym(I)$ in $\widehat\Gamma_t$ and two sets $\cA,\cB$ of subsets of $I$. To see what pair counts miss, arrange six points in three ordered pairs. Choose one point per pair to form a triple. Put it in $\cA$ or $\cB$ according as the number of second choices is even or odd. On each side every point occurs twice, points from different pairs occur together once, and partners never occur together. The identity passes the pair comparison and fails on every listed triple.

\begin{definition}\label{def:moments}
Adjoin one fixed point to $I$. For $A\subseteq I$ let $u_A=(1,\mathbf 1_A)$ be the \emph{augmented indicator} and let $Q_g$ be the permutation matrix with $u_AQ_g=u_{A^g}$. For either family $\mathcal C$ define its \emph{incidence moment} of order $j$ and its \emph{row space} at order $s$ by
\begin{equation}\label{eq:moments}
    M_j(\mathcal C)=\sum_{A\in\mathcal C}u_A^{\otimes j},\qquad
    U_s(\mathcal C)=\Span\{u_A^{\otimes s}:A\in\mathcal C\}.
\end{equation}
Write $A_s(\mathcal C)$ for the integer matrix with rows $u_A^{\otimes s}$ in any order. We take spans and evaluate moments over the field in use.
\end{definition}

The fixed point lets us read counts of smaller orders in the same tensor. It also gives a nonzero row to the empty set. The tensors in \eqref{eq:moments} specify the comparisons mathematically. Except at the first stage the algorithm will use coordinates in much smaller spaces.

\begin{lemma}\label{lem:separation}
Suppose $|\cA|=|\cB|=r>0$. Over any field, for $j\Ge1$ with $j\Ge\min\{|I|,\lfloor\log(2r)\rfloor\}$,
\begin{equation}\label{eq:moment-separation}
        M_j(\cA)Q_g^{\otimes j}=M_j(\cB)
                         \quad\Longleftrightarrow\quad \cA^g=\cB .
\end{equation}
\end{lemma}
\begin{proof}
A match permutes the summands. Conversely equality on the left gives equal sums of every monomial of degree at most $j$ on the two lists of indicators, by padding with the fixed point. The same holds for every polynomial of that degree.

Suppose the symmetric difference of $\cA^g$ and $\cB$ is nonempty. Regard its elements as points of the Boolean cube. While at least two remain, split on a coordinate on which they differ and keep a smaller nonempty side. Starting with the constant one, multiply by that coordinate for the one side and by its complement for the zero side. No coordinate is used twice. Each choice at least halves the number remaining, so after at most $\min\{|I|,\lfloor\log(2r)\rfloor\}$ choices the product isolates a single point of the difference. Common rows cancel in the two sums. Their difference is therefore $1$ or $-1$, nonzero even in characteristic two.
\end{proof}

Group the first $s$ and last $s$ indices of $M_{2s}(\mathcal C)$ into a row and a column index. The resulting matrix is $A_s^{\mathsf T}A_s$, where we suppress $\mathcal C$. Over the reals this matrix has the same row space as $A_s$. Over a finite field the choice of characteristic matters.

\begin{remark}\label{rem:prime-seven}
On four points take the empty set, all four singletons and the whole set. The first five augmented rows form a basis over every field. Yet the row sums of $A_1^{\mathsf T}A_1$ are $14,7,7,7,7$. Over $\F_7$ the all-ones column lies in its kernel, though seven exceeds both the point and set counts.
\end{remark}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:common-prime}
For two families of size $r>0$ take the stages $s=1,2,4,\ldots$ through the first with $2s\Ge\min\{|I|,\lfloor\log(2r)\rfloor\}$. In $N^{O(1)}$ bit operations one can find a prime $|I|<p\Le N^{O(1)}$ such that on both sides at every stage
\begin{equation}\label{eq:gram-space}
         \operatorname{rowspan}_{\F_p}(A_s^{\mathsf T}A_s)
           =\operatorname{rowspan}_{\F_p}A_s=U_s(\mathcal C).
\end{equation}
Consequently every $g$ matching $M_{2s}$ satisfies $U_s(\cA)Q_g^{\otimes s}=U_s(\cB)$ over this field.
\end{lemma}
\begin{proof}
Choose a basis of actual columns of $A_s$ over $\mathbb Q$ and put them in a matrix $C_s$. At $s=1$ use the constant and indicator columns to find the basis. Every column at $2s$ is an entrywise product of two columns at $s$. By bilinearity the pairwise products of columns of $C_s$, including squares, span the new column space. They are themselves actual columns of $A_{2s}$. We can therefore choose $C_{2s}$ from at most $r^2$ binary columns of length $r$.

For each basis the integer $\det(C_s^{\mathsf T}C_s)$ is positive by independence over the reals. By the Gram determinant inequality it is at most $r^r$. There are $O(1+\log\log(r+2))$ stages, so the product $\Delta$ of these integers on both sides has polynomial bit length. Fraction-free elimination suffices throughout since the same norm bounds give polynomial bit lengths for all minors.

Choose $p>|I|$ with $p\nmid\Delta$. If $C_s$ has $k$ columns, its Gram matrix is a principal submatrix of $A_s^{\mathsf T}A_s$. All larger minors of $A_s$ vanish over the integers. Thus
\begin{equation*}
            k\Le\operatorname{rank}_{\F_p}(A_s^{\mathsf T}A_s)
             \Le\operatorname{rank}_{\F_p} A_s\Le k .
\end{equation*}
The inclusion of the first row space in the second now gives \eqref{eq:gram-space}. With $D=Q_g^{\otimes s}$ the matrix of the transported moment is $D^{\mathsf T}A_s^{\mathsf T}A_sD$. Its row space is $U_s(\mathcal C)D$ since the left multiplier is invertible. This proves the transport assertion.

To bound the search let $L$ be $|I|$ plus the bit length of $\Delta$. At most $L$ primes are forbidden. Put $a=8(L+1)^2$ and write $\pi(b)$ for the number of primes at most $b$. In the factorial formula for the valuation of $\binom{2a}{a}$ at a prime $q$, each power of $q$ up to $2a$ contributes at most one. Hence
\begin{equation*}
             2^a\Le\frac{2^{2a}}{2a+1}
                   \Le\binom{2a}{a}\Le(2a)^{\pi(2a)} .
\end{equation*}
As $a/\log(2a)>L$, a sieve through $2a$ and divisibility tests suffice. Finally $|J|$ divides $|I|!$, so $p$ is prime to the order of every subgroup of $J$.
\end{proof}

\subsection{Complete transport of subset families}\label{sec:doubling}

At stage $s$ a full row would have $(|I|+1)^s$ entries. Yet the $r$ rows span a space of dimension at most $r$ for every $s$. The moment just compared tells us how the remaining permutations act on this span. We can thus make the next comparison in coordinates of bounded length.

\begin{proof}[Proof of Proposition~\ref{prop:subsets}]
Reject unequal cardinalities and return $J$ for two empty lists. Otherwise use the stages and field of Lemma~\ref{lem:common-prime}. At stage $s$ retain exactly the elements matching all moments tested through $M_{2s}$. Stop on failure and write a nonempty answer as $\Pi_sw_s$. On each side store the rows $u_A^{\otimes s}$ in a basis of their span. Restricting $Q_g^{\otimes s}$ for $g\in \Pi_s$ and $Q_{w_s}^{\otimes s}$ gives the maps
\begin{equation}\label{eq:stored-action}
       D_s(g):U_s(\cA)\longrightarrow U_s(\cA),\qquad
       P_s:U_s(\cA)\longrightarrow U_s(\cB).
\end{equation}
These are isomorphisms by \eqref{eq:gram-space}, since $\Pi_s$ fixes the source moments. Store $P_s$ and $D_s(g)$ for generators of $\Pi_s$. At $s=1$ compare $M_2$ as a field-valued string on ordered pairs of the augmented domain by Proposition~\ref{prop:explicit}. Elimination on the augmented rows gives the bases and restrictions.

For the next test write $u_{A,s}$ for a stored row and form
\begin{equation*}
             X_s=\sum_{A\in\cA}u_{A,s}^{\otimes4},\qquad
             Y_s=\sum_{B\in\cB}u_{B,s}^{\otimes4}.
\end{equation*}
Each fourth power here gives the order $4s$ needed at the next stage. To justify the comparison, let $\iota$ be either basis inclusion into the original tensor space. It has a linear retraction $\tau$ with $\iota\tau=1$. Then $\iota^{\otimes4}\tau^{\otimes4}=1$, so the fourth power of the inclusion is injective. The two inclusions carry $X_s,Y_s$ to the corresponding moments of order $4s$. The algorithm never constructs $\iota$ or $\tau$. By \eqref{eq:stored-action}, $gw_s$ with $g\in \Pi_s$ passes exactly when
\begin{equation}\label{eq:moment-test}
              X_sD_s(g)^{\otimes4}=Y_s(P_s^{-1})^{\otimes4}.
\end{equation}
The subgroup $\Pi_s$ has order prime to $p$ and belongs to $\widehat\Gamma_t$ by Lemma~\ref{lem:sections}. Apply Proposition~\ref{prop:nonmodular} to its genuine representation in \eqref{eq:moment-test}. A nonempty answer $Kk$ gives $\Pi_{2s}=K$ and $w_{2s}=kw_s$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
  space/.style={draw=Accent!60,fill=Accent!5,rounded corners=2pt,align=center,
    minimum width=3.15cm,minimum height=1.14cm,inner sep=4pt},
  test/.style={space,draw=Copper!60,fill=Copper!5},
  op/.style={font=\footnotesize,text=Ink,fill=white,inner sep=1pt,align=center}]
  \node[space] (base) at (0,0) {$u_{A,s}\in U_s$\\[-1pt]$\dim U_s\Le r$};
  \node[space] (sq) at (5.15,0) {$u_{A,s}^{\otimes2}\in U_s^{\otimes2}$\\[-1pt]$\dim U_s^{\otimes2}\Le r^2$};
  \node[space] (span) at (10.3,0) {$U_{2s}\subseteq U_s^{\otimes2}$\\[-1pt]$\dim U_{2s}\Le r$};
  \node[test] (four) at (5.15,-2.15) {$u_{A,s}^{\otimes4}\in U_s^{\otimes4}$\\[-1pt]$\dim U_s^{\otimes4}\Le r^4$};
  \node[test] (sum) at (10.3,-2.15) {$X_s\in U_s^{\otimes4}$\\[-1pt]one vector};
  \draw[gi arrow] (base) -- node[op] {square} (sq);
  \draw[gi arrow] (sq) -- node[op] {span} (span);
  \draw[gi arrow,draw=Copper] (sq) -- node[op,left=2pt] {square} (four);
  \draw[gi arrow,draw=Copper] (four) -- node[op] {sum} (sum);
  \draw[gi arrow,dashed] (sum) -- node[op,right=2pt] {recover\\span} (span);
\end{tikzpicture}
\space
\caption{Doubling on the source side. Extract a basis from the squared rows by elimination. Square all rows again and sum to get the vector in \eqref{eq:moment-test}. Surviving maps carry one new span onto the other.}\label{fig:moment-spans}
\end{figure}

To update the bases, form the rows $u_{A,s}^{\otimes2}$ on each side, choose a basis from them and express them in it, as in Figure~\ref{fig:moment-spans}. For a generator $l$ of $K$ and the new representative use the restrictions of
\begin{equation*}
                D_s(l)^{\otimes2}\qquad\text{and}\qquad
                    \bigl(D_s(k)P_s\bigr)^{\otimes2}.
\end{equation*}
These restrictions exist by Lemma~\ref{lem:common-prime} at $2s$. Flattening the fourth power in the stored basis also recovers the new span. With $\iota_2=\iota^{\otimes2}$ the flattened matrix $Z$ becomes $\iota_2^{\mathsf T}Z\iota_2$ in full coordinates. Since $\iota_2$ has a right inverse, the latter matrix has the same rank as $Z$. By \eqref{eq:gram-space} this is the dimension of the span of the squared rows. The rows of $Z$ lie in this span, so they generate it.

For $l$ and $k$ evaluate their straight-line programs in the generators of $\Pi_s$ on the stored matrices. This restores the invariant even when an intermediate map fails to permute the listed rows.

Every match passes each test. At the last stage \eqref{eq:moment-separation} gives the converse, so the final coset is the complete answer. The spans have dimension at most $r$. Each squared row has at most $r^2$ entries, and the comparison has dimension at most $r^4$, with at most $r^8$ entries per generator matrix. At a leaf of this vector comparison the local fourth tensor power has dimension at most $(r^4)^4=r^{16}$.

The next stage starts again with at most $r$ basis rows. Compress the groups on $I$ after each comparison and keep fresh matrices over the same field. Thus each input has size polynomial in the original $N$, and the sum of all the costs is $(\mathfrak q_t N)^{O(1)}$.
\end{proof}
\FloatBarrier
\space

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}